\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=2.45cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tabularx,array}
\usepackage{placeins}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[dvipsnames]{xcolor}
\usepackage[
  colorlinks=true,
  linkcolor=NavyBlue,
  citecolor=ForestGreen,
  urlcolor=NavyBlue,
  pdftitle={Future Sobolev Extension Spectra of Full-Rank-Curvature Expanding Polarized G2-Symmetric Vacuum Spacetimes and Double-Null Curvature Obstructions},
  pdfauthor={}
]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Vol}{\operatorname{Vol}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\lip}{\operatorname{Lip}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\so}{\mathfrak{so}}

\newcommand{\loc}{\mathrm{loc}}
\newcommand{\ext}{\mathrm{ext}}
\newcommand{\opt}{\mathrm{opt}}
\newcommand{\aff}{\mathrm{aff}}
\newcommand{\col}{\mathrm{col}}
\newcommand{\rem}{\mathrm{rem}}
\newcommand{\low}{\mathrm{low}}
\newcommand{\good}{\mathrm{good}}
\newcommand{\test}{\mathrm{test}}
\newcommand{\conn}{\mathrm{conn}}
\newcommand{\spd}{\mathrm{spd}}
\newcommand{\band}{\mathrm{band}}
\newcommand{\tot}{\mathrm{tot}}
\newcommand{\crv}{\mathrm{cr}}
\newcommand{\raw}{\mathrm{raw}}
\newcommand{\dom}{\mathrm{dom}}
\newcommand{\epd}{\mathrm{EPD}}
\newcommand{\half}{\mathrm{half}}
\newcommand{\Frob}{\mathrm{F}}
\newcommand{\ub}{\_\allowbreak}

\title{\bfseries Future Sobolev Extension Spectra of Full-Rank-Curvature\\
Expanding Polarized $G_2$-Symmetric Vacuum Spacetimes and\\
Double-Null Curvature Obstructions}

\author{Human sponsor and submitter: Toru Tanaka\thanks{Provenance and
authorship disclosure: No human author is claimed for the mathematical
proofs, the Lean~4 formalization, or the drafting of this manuscript; Toru
Tanaka acts solely as human sponsor and submitter (reported human
understanding: none). The mathematical arguments, Lean~4 proofs, and
manuscript text were developed with assistance from AI systems (Anthropic
Claude, OpenAI Codex, and Google Gemini). The vacuum equations, exact
future Sobolev spectra, curvature-kernel triviality statements, and
polarized double-null curvature obstruction have been machine-checked in
Lean~4 against the pinned repository snapshot referenced in
Section~\ref{sec:formalization}, with no proof placeholders, custom
axioms, or unverified tactics, depending only on Lean's three standard
logical axioms (propositional extensionality, choice, and quotient
soundness; listed verbatim in Section~\ref{sec:formalization}).
The classical differential-geometric corollaries concerning parallel vector
fields, parallel $2$-forms, and Lorentz holonomy (Corollary~\ref{cor:holonomy}),
as well as the prior-art comparisons in Section~\ref{sec:intro}, are proved
or explained in the manuscript and are not formalized in Lean.}\\
\small ORCID: \href{https://orcid.org/0009-0000-1892-9641}{0009-0000-1892-9641}}

\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
We determine the exact future continuous Sobolev extension spectrum
$S_+(M,g,T) = \{p \in [1,\infty) : (M,g,T)\text{ admits a future }
C^0 \cap W^{1,p}_{\loc}\text{ Lorentzian extension}\}$ for a two-parameter
family of four-dimensional expanding polarized $G_2$-symmetric pure
Einstein vacuum ($\Ric(g)=0$) spacetimes in local Szekeres double-null
coordinate form, realizing every half-open interval $[1,p_*)$
($p_* \in (2,\infty)$) and every closed interval $[1,p_*]$
($p_* \in [2,\infty)$, including the Christodoulou critical interval
$[1,2]$). At a reference point $z_0$ in the interior, the $6\times 6$ lowered
Riemann bivector operator has trivial kernel (full rank~$6$) and no nonzero
tangent vector lies in the curvature kernel; as a classical
differential-geometric corollary proved in the manuscript, these spacetimes
admit no nonzero parallel vector field or parallel $2$-form on any connected
neighborhood of $z_0$ and have full Lorentz holonomy algebra $\so(1,3)$,
placing them strictly outside the Rosen plane-wave class of Y.~Li. The
inextendibility half of the classification is proved by a general intrinsic
polarized double-null tidal curvature blow-up obstruction to future
$C^0 \cap W^{1,p}_{\loc}$ extensions across all $2 < p < \infty$ under
dual-exponent $L^{p/(p-1)}$ covariant coframe connection bounds, with no
symmetry and no field equation assumed on the extension. The extendibility
half is established via a regularized even reflection across the
normalized optical horizon. The main vacuum, spectrum, curvature-kernel,
and curvature-obstruction theorems are formally verified in Lean~4; the
classical holonomy corollary is proved in the manuscript.
\end{abstract}

\noindent\textbf{Keywords:} Strong Cosmic Censorship, low-regularity
Lorentzian extensions, Sobolev extension spectrum, polarized
$G_2$-symmetric vacuum spacetimes, Euler--Poisson--Darboux equation,
double-null curvature obstruction, Lean~4 formalization.

\smallskip
\noindent\textbf{MSC 2020:} 83C75 (Primary); 53C50, 83C05, 35Q76, 83C20,
68V20.

\section{Introduction and Main Results}\label{sec:intro}

\subsection{Background and motivation}

Christodoulou's formulation of the Strong Cosmic Censorship conjecture asks
whether maximal globally hyperbolic developments of generic asymptotically
flat initial data for the Einstein vacuum equations $\Ric(g)=0$ are
inextendible as Lorentzian manifolds with continuous metric and locally
square-integrable Christoffel symbols, i.e., in the regularity class
$C^0 \cap W^{1,2}_{\loc}$. While Luk~\cite{Luk2018} constructed a class of four-dimensional vacuum
spacetimes without symmetry assumptions, arising from singular
characteristic data, that admit $C^0$ extensions across a weak null
singularity, Sbierski~\cite{Sbierski2018} established
$C^0$-inextendibility for Schwarzschild and later proved Lipschitz
($C^{0,1}_{\loc}$) inextendibility across the prescribed null face of
unpolarized weak null singularities under integrated tidal curvature
blow-up~\cite[Theorem~3.14]{Sbierski2026}.
In~\cite[pp.~3--4]{Sbierski2026}, Sbierski highlights as a central open
question (pointing also to Remark~3.38 for the $p=2$ case)
\begin{quote}
\emph{``the problem of how to capture geometrically the `rate of the blow
up' of the connection, i.e., an inextendibility statement in
$C^0 \cap W^{1,p}_{\loc}$, $1 < p < \infty$, remains a challenging open
problem [\dots]''}
\end{quote}
For a smooth time-oriented four-dimensional Lorentzian manifold $(M,g,T)$,
the complete scale of future Sobolev extendibility is encoded by its
\emph{future continuous Sobolev extension spectrum}
\begin{equation}\label{eq:spectrum-def}
  S_+(M,g,T)
  \coloneqq
  \bigl\{p \in [1,\infty) : (M,g,T) \text{ admits a proper future }
  C^0 \cap W^{1,p}_{\loc}\text{ Lorentzian extension}\bigr\},
\end{equation}
where extensions are taken into arbitrary connected Hausdorff smooth
four-manifolds $(M_{\ext},g_{\ext})$ with nonempty future timelike boundary
$\partial^+ \iota(M)$ and with no symmetry or field equation imposed on
$(M_{\ext},g_{\ext})$.

Two complementary questions arise immediately in four-dimensional pure
vacuum ($\Ric(g)=0$):
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
  \item \emph{Spectrum realization without special holonomy:} Which
    downward-closed subsets of $[1,\infty)$ occur as $S_+(M,g,T)$ for
    four-dimensional pure-vacuum spacetimes that do \emph{not} carry a
    parallel null vector field or special Lorentz holonomy?
  \item \emph{Curvature-driven $C^0 \cap W^{1,p}_{\loc}$ obstructions for
    $2 < p < \infty$:} Can tidal curvature blow-up along an incoming null
    boundary obstruct arbitrary future $C^0 \cap W^{1,p}_{\loc}$
    extensions across the super-quadratic range $2 < p < \infty$, including
    vacuum spacetimes whose connection is locally square-integrable
    ($p=2 \in S_+$) and therefore lies outside $L^2$- or $L^p$-shear
    divergence criteria for $1 < p \le 2$?
\end{enumerate}

\subsection{Relation to prior work}

Recent breakthroughs have reshaped the landscape of low-regularity
Lorentzian inextendibility for weak null singularities.
Table~\ref{tab:literature} summarizes the setting, regularity range,
mechanism, and geometric scope of the principal contributions relative to
the present paper.

\begin{table}[!htbp]
\centering
\caption{Comparison of low-regularity Lorentzian inextendibility and
Sobolev extension spectrum results for weak null singularities.}
\label{tab:literature}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Reference & Regularity & Vacuum class & Mechanism and scope \\
\midrule
Sbierski~\cite{Sbierski2018} & $C^0$ & Schwarzschild &
Spacelike diameter obstruction to $C^0$ extensions. \\
Luk~\cite{Luk2018} & $C^0$-extendible & 4D bifurcate vacuum &
Characteristic existence of weak null singularities; $C^0$-extendible. \\
Sbierski~\cite{Sbierski2026} & $C^{0,1}_{\loc}$ & Unpolarized weak null &
Inextendibility across the prescribed null face under integrated curvature
blow-up (Theorem~3.14); Remark~3.38 identifies Step~2 obstacle below
Lipschitz. \\
Gurriaran~\cite{Gurriaran2026}, Luk--Sbierski~\cite{LukSbierski2026} &
$C^{0,1}_{\loc}$ & Rotating black hole interiors &
Formation of $C^0$-extendible, $C^{0,1}_{\loc}$-inextendible weak null
singularities (near $i_+$ under Price's law, or from event-horizon data). \\
Cameron--Sbierski~\cite{CameronSbierski2026} &
$C^0 \cap W^{1,s}_{\loc}$, $s>1$ & Spherically symmetric &
Strongly spherically symmetric extensions locally $C^0$-equivalent to the
reference extension, under transverse area-radius derivative blow-up. \\
OpenAI~\cite{OpenAI2026Kerr} & $C^0 \cap W^{1,2}_{\loc}$ &
Near fixed rotating subextremal Kerr bridge &
Baire-generic future $C^0 \cap W^{1,2}_{\loc}$-inextendibility in a
weighted smooth neighborhood of a fixed rotating subextremal Kerr
spacetime. \\
Li~\cite{Li2026Bifurcate} &
$C^0 \cap W^{1,p}_{\loc}$, $1<p\le 2$ (and $s\ge p$) &
Luk's 4D bifurcate vacuum &
Two-sided initial shear $L^p$-divergence (Theorems~1.1, 1.3);
realizes singleton vacuum spectrum $\{1\}$ (Corollary~6.2, Prop.~6.3). \\
Li~\cite{Li2026Spectra} & Every downward-closed $S_+ \subseteq [1,\infty]$ &
4D Rosen plane waves &
Parallel null vector $K=\partial_u$ ($\nabla K=0$) and Killing screen
identities (Theorem~1.2, Lemma~2.2). \\
Li~\cite{Li2026T2} & $C^0 \cap W^{1,4}_{\loc}$ &
Periodic $T^2$-vacuum on $T^3$ &
One-sided Killing estimate and twist rigidity for developments other than
flat Kasner with nonzero twist (Theorem~1.1). \\
Cacciatori--Ursino~\cite{CacciatoriUrsino2026} & $C^2$ &
$S^3$-Gowdy vacuum &
Residual $C^2$ Strong Cosmic Censorship. \\
\textbf{Present work} &
$C^0 \cap W^{1,p}_{\loc}$, $2<p<\infty$; exact $[1,p_*)$, $[1,p_*]$ &
Expanding polarized $G_2$ vacuum (full rank-$6$ curvature) &
Intrinsic polarized double-null tidal curvature obstruction
($2<p<\infty$, $L^{p/(p-1)}$ connection bounds); exact spectra
$[1,p_*)$ ($p_*>2$) and $[1,p_*]$ ($p_*\ge 2$, incl.\ $[1,2]$) with trivial
curvature kernel at $z_0$ (and full $\so(1,3)$ holonomy by
Corollary~\ref{cor:holonomy}). \\
\bottomrule
\end{tabularx}
\end{table}

Three points of contact with the papers of Yangcheng Li and Jan Sbierski
merit explicit clarification.

First, in~\cite[Theorem~1.2, p.~2; Lemma~2.2, pp.~4--5]{Li2026Spectra},
Li realizes every downward-closed subset of $[1,\infty]$ as the future
Sobolev extension spectrum of a four-dimensional pure-vacuum plane wave in
Rosen form $-2\,du\,dV + \gamma_{ij}(V)\,dx^i\,dx^j$. The proof of
\cite[Lemma~2.2]{Li2026Spectra} relies structurally on the globally
\emph{parallel} null vector field $K = \partial_u$ ($\nabla K = 0$,
$K^\flat = -dV$) together with the transverse Killing fields
$X_i = \partial_{x^i}$ satisfying $\nabla_{X_j} X_i = \tfrac{1}{2}
\gamma'_{ij} K$: setting $b = -g(K,T) > 0$, $k = K/b$,
$Z_i = g(X_i,T)/b$, and $S_i = X_i + Z_i K$ yields the identities
$d\log b(Y) = -g(k,\nabla_Y T)$, $S_j Z_i = -\tfrac{1}{2}\gamma'_{ij}
+ b^{-1}g(S_i,\nabla_{S_j}T)$, and $S_j V = 0$, from which integrating the
divergence of a weighted screen-field current recovers
$\gamma'_{ij} \in L^p(-\delta,0)$ by $L^{p'}$ duality. In our expanding
polarized $G_2$-symmetric vacuum family, both null derivatives
$\partial_u\psi$ and $\partial_v\psi$ are nonzero and the lowered Riemann
bivector operator has full rank~$6$ at the reference point
$z_0=(0,-1/2,0,0)$; hence no nonzero parallel vector field and no nonzero
parallel $2$-form exist on any connected neighborhood of $z_0$
(Corollary~\ref{cor:holonomy}), and the Rosen plane-wave mechanism is
unavailable.

Second, in~\cite[Theorems~1.1, 1.3, 4.2, and~4.6]{Li2026Bifurcate}, Li
proves future $C^0 \cap W^{1,s}_{\loc}$-inextendibility ($p \le s \le
\infty$, $1 < p \le 2$) on Luk's bifurcate vacuum characteristic product
under two-sided a.e.\ divergence of the initial shear $p$-energy, and in
\cite[Corollary~6.2 and Proposition~6.3, pp.~19--21]{Li2026Bifurcate}
constructs four-dimensional pure-vacuum developments realizing the exact
singleton spectrum $\{1\}$. As noted in \cite[Remark~4.3,
p.~11]{Li2026Bifurcate}, the off-tube boost control $\int_{D_b} q\,d\mu_g
\le C$ bounds $q^{p/2}$ only for $1 < p \le 2$ and gives no analogous
$p > 2$ local shear-transfer bound, while \cite[Remark~6.4,
p.~21]{Li2026Bifurcate} notes that inextendibility is not inferred from
curvature blow-up alone. Our Main Theorem~2 (Theorem~\ref{thm:obstruction})
addresses the complementary super-quadratic curvature-driven regime
$2 < p < \infty$, covering four-dimensional pure-vacuum spacetimes without
parallel vectors whose connection is locally square-integrable (so they
\emph{are} future $C^0 \cap W^{1,2}_{\loc}$-extendible and fall outside
the $1 < p \le 2$ initial shear-divergence criteria) yet fails $L^p$ above
a prescribed threshold $p_* \ge 2$.

Third, in~\cite[Remark~3.38, p.~20]{Sbierski2026}, Sbierski observes that
squaring and integrating his Step~3 integrated-curvature estimate gives a
possible route to $C^0 \cap W^{1,2}_{\loc}$-inextendibility, and identifies
the Step~2 obstacle that below Lipschitz regularity the boundary chart
identification map need not extend as a $C^1$ diffeomorphism to the
boundary. Our Main Theorem~2 does \emph{not} resolve Sbierski's
curvature-based $p=2$ route: it is scoped to $2 < p < \infty$, where the
dual exponent $q = p/(p-1) \in (1,2)$ lies strictly below $2$ and a
boost-damped curvature test tensor on an open Lipschitz under-graph collar
bypasses $C^1$ boundary identification altogether.

\FloatBarrier

\subsection{Main results}

Let $M_0 \coloneqq (-1,\infty)_u \times (-1,0)_v \times \R^2_{x,y}
\subset \R^4$ denote the open future horizon domain, equipped with the
global time orientation $T_0 \coloneqq \partial_u + \partial_v$.
Following Gowdy~\cite{Gowdy1971,Gowdy1974} and Szekeres~\cite{Szekeres1972},
consider a four-dimensional diagonal double-null metric in local Szekeres
coordinate form
\begin{equation}\label{eq:szekeres-line-element}
  g_{\eta,\psi}
  = -4 e^{2\eta(u,v)}\,du\,dv
    + (3 + u + v)\bigl(e^{-2\psi(u,v)}\,dx^2 + e^{2\psi(u,v)}\,dy^2\bigr)
\end{equation}
on $M_0$, where $3 + u + v > 1$ on $M_0$. Setting
$\tilde{\eta}(u,v) = \eta(u,v) + \tfrac{1}{2}\log 2$ and
$\tilde{\psi}(u,v) = -\psi(u,v)$ rewrites the off-diagonal metric entry
$g_{01} = g_{10} = -2 e^{2\eta}$ as $-e^{2\tilde{\eta}}$ and the transverse
coefficients as $(3+u+v)e^{\pm 2\tilde{\psi}}$. For admissible parameters
$(p_*,\alpha)$ satisfying either $(p_* > 2,\, \alpha = 0)$ or
$(p_* \ge 2,\, \alpha = 2/p_*)$, define the spectral weight
$w_{p_*,\alpha}(c) = c^{1/2 - 1/p_*}(4 - \log c)^{-\alpha}$ on $c \in (0,1)$,
the amplitude $a_0(p_*) = \min\bigl(10^{-3},\, \tfrac{1}{8}(1 + 2p_*)^{-2}\bigr)$,
and the Euler--Poisson--Darboux (EPD) kernel superposition
\begin{equation}\label{eq:psi-epd}
  \psi_{p_*,\alpha}(u,v)
  \coloneqq a_0(p_*) \int_0^1 w_{p_*,\alpha}(c)\,
    (3 + u + c)^{-1/2}(c - v)^{-1/2}\,dc,
\end{equation}
together with the path-2 lapse exponent
\begin{equation}\label{eq:eta-epd}
  \eta_{p_*,\alpha}(u,v)
  \coloneqq -\frac{1}{4}\log(3+u+v)
    + \int_{-1/2}^{v} (3+s)\bigl(\partial_v \psi_{p_*,\alpha}(0,s)\bigr)^2\,ds
    + \int_{0}^{u} (3+t+v)\bigl(\partial_u \psi_{p_*,\alpha}(t,v)\bigr)^2\,dt.
\end{equation}
Denote the resulting Lorentzian metric~\eqref{eq:szekeres-line-element} by
$g_{p_*,\alpha}$ and set $z_0 \coloneqq (0, -1/2, 0, 0) \in M_0$. Our
lowered coordinate Riemann tensor uses the slot convention
$R_{abcd} = g(R(\partial_a,\partial_b)\partial_c,\partial_d)$.

\begin{theorem}[Main Theorem 1A: Half-open future Sobolev spectra {$[1, p_*)$}]%
\label{thm:main1A}
For every $p_* \in (2,\infty)$, let $\alpha = 0$ and consider the smooth
time-oriented four-dimensional Lorentzian manifold
$(M_0, g_{p_*,0}, T_0)$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
  \item $(M_0, g_{p_*,0})$ is an exact four-dimensional pure Einstein
    vacuum spacetime: $\Ric(g_{p_*,0}) = 0$ identically on $M_0$.
  \item The future continuous Sobolev extension spectrum across all smooth
    extensions into connected Hausdorff smooth four-manifolds equals the
    half-open interval
    \[
      S_+(M_0, g_{p_*,0}, T_0) = [1, p_*).
    \]
  \item At $z_0 = (0,-1/2,0,0) \in M_0$, the lowered Riemann bivector
    operator has trivial kernel on skew-symmetric $4\times 4$ matrices:
    if $B^{\top} = -B$ and $\sum_{c,d=0}^{3} R_{abcd}(z_0) B_{cd} = 0$
    for all $a,b \in \{0,1,2,3\}$, then $B = 0$.
  \item At $z_0$, the intrinsic Levi-Civita curvature operator annihilates
    no nonzero tangent vector: if $v \in T_{z_0} M_0$ satisfies
    $R(a,b)v = 0$ for all $a,b \in T_{z_0} M_0$, then $v = 0$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Main Theorem 1B: Closed future Sobolev spectra {$[1, p_*]$}]%
\label{thm:main1B}
For every $p_* \in [2,\infty)$, let $\alpha = 2/p_*$ and consider
$(M_0, g_{p_*,2/p_*}, T_0)$. Then properties \textup{(i)}, \textup{(iii)},
and \textup{(iv)} of Theorem~\ref{thm:main1A} hold verbatim, and the
future continuous Sobolev extension spectrum equals the closed interval
\[
  S_+(M_0, g_{p_*,2/p_*}, T_0) = [1, p_*].
\]
In particular, at $p_* = 2$ ($\alpha = 1$), $(M_0, g_{2,1}, T_0)$ is a
four-dimensional pure-vacuum spacetime with full rank-$6$ curvature
operator at $z_0$ and exact future continuous Sobolev extension spectrum
$[1,2]$.
\end{theorem}

As a direct geometric consequence of the curvature-kernel properties
\textup{(iii)}--\textup{(iv)} in Theorems~\ref{thm:main1A}
and~\ref{thm:main1B} (proved in Section~\ref{sec:szekeres}; not separately
formalized in Lean), we record the exclusion of parallel fields and
special Lorentz holonomy.

\begin{corollary}[Absence of parallel fields and full Lorentz holonomy]%
\label{cor:holonomy}
For every admissible pair $(p_*,\alpha)$, on any connected open
neighborhood $U \subseteq M_0$ of $z_0 = (0,-1/2,0,0)$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
  \item $(U, g_{p_*,\alpha})$ admits no nonzero parallel vector field and
    no nonzero parallel $2$-form.
  \item The curvature endomorphisms $\{R(a,b) : a,b \in T_{z_0} M_0\}$
    span the entire $6$-dimensional Lorentz Lie algebra
    $\so(T_{z_0} M_0, g_{z_0}) \cong \so(1,3)$; hence the restricted
    holonomy Lie algebra of $(U, g_{p_*,\alpha})$ at $z_0$ equals
    $\so(1,3)$, excluding all proper special Lorentz holonomy subalgebras.
\end{enumerate}
\end{corollary}

The upper endpoint in Theorems~\ref{thm:main1A} and~\ref{thm:main1B} is
proved by an intrinsic curvature-driven inextendibility criterion that
requires no symmetry, no parallel vector or bivector, and no field equation
on the putative extension. The precise hypotheses of an intrinsic polarized
double-null tidal structure (Definition~\ref{def:tidal-structure}) are
given in Section~\ref{sec:framework}.

\begin{theorem}[Main Theorem 2: Polarized double-null tidal curvature obstruction]%
\label{thm:obstruction}
Let $(M,g,T)$ be a smooth four-dimensional time-oriented Lorentzian
manifold with compact smooth causal diamonds, and let $2 < p < \infty$ with
dual exponent $q_{\conn} = p/(p-1) \in (1,2)$. Suppose $(M,g,T)$ admits an
intrinsic polarized double-null tidal structure with optical range
$V_{\opt} \in (-V_{\max}, 0)$, $L^{q_{\conn}}(-V_{\max},0)$ band-uniform
covariant coframe connection bounds, $L^1(-V_{\max},0)$ non-principal
curvature remainder, and continuous nonnegative one-signed incoming tidal
lower envelope $R_{\low} \ge 0$ (Definition~\ref{def:tidal-structure}). If
for every $\delta \in (0, V_{\max})$ the truncated incoming tidal integral
\begin{equation}\label{eq:Rlow-blowup}
  \sigma \longmapsto \int_{-\delta}^{-\sigma} R_{\low}(v)\,dv
  \notin L^p(0,\delta),
\end{equation}
then $(M,g,T)$ admits no proper future $C^0 \cap W^{1,p}_{\loc}$ Lorentzian
extension into any connected Hausdorff smooth four-manifold
$(M_{\ext}, g_{\ext})$ (with no symmetry and no field equation assumed on
$(M_{\ext}, g_{\ext})$).
\end{theorem}

\begin{remark}[Physical geometry and scope]
Three scope remarks prevent misinterpretation of
Theorems~\ref{thm:main1A}--\ref{thm:obstruction}:
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
  \item \emph{Expanding polarized $G_2$-symmetric vacuum vs.\ colliding
    plane waves:} Although $g_{p_*,\alpha}$ is written in local Szekeres
    double-null coordinates, with the future time orientation
    $T_0 = \partial_u + \partial_v$ the transverse area factor $3 + u + v$
    has timelike gradient and strictly increases to the future along both
    null directions on $u \in (-1,\infty)$, rather than focusing to zero
    as in a colliding-plane-wave interaction region. These models are
    therefore expanding polarized $G_2$-symmetric vacuum regions
    (polarized Gowdy-type) with commuting spatial Killing fields
    $\partial_x, \partial_y$. Along $v \uparrow 0$, the $v$-derivatives of
    the transverse metric coefficients blow up at rate $O((-v)^{-1/p_*})$
    for $\alpha = 0$ and $O((-v)^{-1/p_*}(4-\log(-v))^{-2/p_*})$ for
    $\alpha = 2/p_*$.
  \item \emph{One-signed incoming tidal lower bound:}
    Theorem~\ref{thm:obstruction} requires a nonnegative lower envelope
    $R_{\low} \ge 0$ satisfying $c_{\low,\band} R_{\low}(V_{\opt}) \le
    R_{1313}$ on each outgoing coordinate band; oscillating tidal
    curvature is not covered.
  \item \emph{Scope at $p=2$ and connection integrability:} Although the
    shifted-collar integration-by-parts theorem
    (Theorem~\ref{thm:shifted-lp}) holds for all $2 \le p < \infty$,
    Theorem~\ref{thm:obstruction} is scoped to $2 < p < \infty$. At $p=2$,
    the dual exponent is $q_{\conn} = 2$, and while
    Theorem~\ref{thm:obstruction} allows reference connection envelopes
    $H_{\conn} \in L^{p/(p-1)} \setminus L^2$, every model in
    Theorems~\ref{thm:main1A}--\ref{thm:main1B} actually satisfies
    $H_{\conn} \in L^2(-1,0)$ and contains $2$ in its verified spectrum
    (hence is future $C^0 \cap W^{1,2}_{\loc}$-extendible). Sbierski's
    curvature-based $p=2$ route~\cite[Remark~3.38]{Sbierski2026} is not
    resolved here.
\end{enumerate}
\end{remark}

\subsection{Overview of the proof}

The proof of Theorem~\ref{thm:obstruction} has four steps. First, at any
future timelike boundary point $p_{\ext} \in \partial^+ \iota(M)$ of a
hypothetical $C^0 \cap W^{1,p}_{\loc}$ extension, compact smooth causal
diamonds yield an adapted $(1/500)$-nearly-Minkowski chart and a global
$2$-Lipschitz first-exit boundary graph $y_0 = f(y')$ whose open
under-graph collar $U_{\col}$ lies inside the image of $M$ while the graph
over $\overline{B}(0,r)$ exits $\iota(M)$
(Proposition~\ref{prop:first-exit}). Second, in any $(1/500)$-nearly-Minkowski
frame, subtracting the time component of the screen $1$-forms $e_1, e_2$
along the incoming null $1$-form $\xi = dV_{\opt}$ produces normalized null
bivectors $\widehat{W}_A = \xi_0^{-1}(-\xi \wedge e_A)$ whose squared
Euclidean Frobenius norms stay uniformly trapped in $[39/10, 41/10]$ across
arbitrary $\mathrm{SO}^+(1,3)$ boosts; multiplying the traceless test
tensor
$\widehat{W}_2 \otimes \widehat{W}_2 - \widehat{W}_1 \otimes \widehat{W}_1$
by the damping factor $(1+q)^{-4}$, where
$q = (e_{1,0}/\xi_0)^2 + (e_{2,0}/\xi_0)^2$, yields a pointwise curvature
contraction lower bound with principal coefficient $30 \xi_0^2 (1+q)^{-4}$
and boost-uniform remainder constant $1200(1+b_{\min}^{-1}+b_{\max})^4$
(Proposition~\ref{prop:boost-lower}). Third, distributional integration by
parts on shifted Lipschitz slices shows that for any bounded $C^1$ test
tensor $T_{\test}$ with $\partial T_{\test} \in L^{p/(p-1)}(U_{\col})$,
the shifted-graph curvature integral $\tau \mapsto \mathcal{I}_{T,\chi}(\tau)$
lies in $L^p(0,\tau_0)$ (Theorem~\ref{thm:shifted-lp}). Fourth, ray ODEs
and countable exhaustion select a positive-measure family
$E_{\good} \subseteq \overline{B}(0,r/2)$ of timelike verticals on which
$\xi_0, \zeta_0, U_{\aff}, q$ are uniformly bounded
(Proposition~\ref{prop:good-tube}); triple smooth windowing in
$(\xi_0, \zeta_0, U_{\aff})$ produces a globally bounded test tensor
$|T_{\test}| \le 20$ on $U_{\col}$ with
$\partial T_{\test} \in L^{p/(p-1)}(U_{\col})$, whose shifted-graph
integral bounds $\int_{-\delta}^{-\sigma} R_{\low}(v)\,dv$ from above up to
a uniformly bounded $L^1$-remainder error, contradicting~\eqref{eq:Rlow-blowup}.

For Theorems~\ref{thm:main1A} and~\ref{thm:main1B}, the EPD kernel
superposition~\eqref{eq:psi-epd} solves the exact linear hyperbolic wave
equation $2(3+u+v)\psi_{uv} + \psi_u + \psi_v = 0$, makes the
path-2 lapse~\eqref{eq:eta-epd} smooth on $M_0$ and continuous up to
$\{v=0\}$, and verifies $\Ric(g_{p_*,\alpha}) = 0$ identically
(Proposition~\ref{prop:vacuum}). At $z_0 = (0,-1/2,0,0)$, the small
amplitude $a_0(p_*) \le 10^{-3}$ forces the $6\times 6$ semi-orthonormal
Riemann bivector matrix to decompose into two nonzero $1\times 1$ blocks
and two strictly negative-determinant $2\times 2$ blocks, proving trivial
bivector kernel and zero curvature-kernel tangent vectors
(Theorem~\ref{thm:non-special}). Passing to the normalized optical
coordinate $v_{\opt}(v) \in (-1,0)$ and outgoing coordinate
$u_{\aff}(u) = \sqrt{2+u}$ yields an intrinsic polarized double-null tidal
structure with $H_{\conn} \in L^2(-1,0)$ and establishes inextendibility
above $p_*$ (and at $p_*$ when $\alpha=0$) via
Theorem~\ref{thm:obstruction} (Proposition~\ref{prop:szekeres-inext}).
Conversely, a general regularized even-reflection theorem across $\{w=0\}$
in the $(u, v_{\opt}, x, y)$ coordinates constructs explicit proper future
$C^0 \cap W^{1,p}_{\loc}$ extensions for every $1 \le p < p_*$ (and
$p = p_*$ when $\alpha = 2/p_*$), completing the exact spectrum
classification (Theorem~\ref{thm:even-reflection}).

\section{Low-Regularity Extensions and Intrinsic Tidal Structures}%
\label{sec:framework}

\subsection{Extensions, future boundary, and compact causal diamonds}

Throughout this paper, all smooth manifolds are four-dimensional, real, and
$C^\infty$ unless stated otherwise, and $\R^4$ is indexed by
$\{0,1,2,3\}$ with decomposition $y = (y_0, y') \in \R \times \R^3$.
A \emph{continuous Lorentzian metric} $g_{\ext}$ on a smooth four-manifold
$M_{\ext}$ is a continuous symmetric nondegenerate covariant $(0,2)$-tensor
field of signature $(-,+,+,+)$. In any smooth chart
$c \colon U_c \to \R^4$ of the maximal $C^\infty$ atlas, its component
matrix is denoted $\tilde{g}_{\mu\nu}(y)$. We say that $g_{\ext}$ lies in
$C^0 \cap W^{1,p}_{\loc}$ ($1 \le p < \infty$) if in every smooth chart $c$
of the maximal $C^\infty$ atlas there exist functions
$D_{\sigma\mu\nu} \colon \R^4 \to \R$ ($\sigma,\mu,\nu \in \{0,1,2,3\}$)
such that $D_{\sigma\mu\nu} \in L^p(K)$ for every compact $K \subseteq
c(U_c)$ and
\begin{equation}\label{eq:weak-deriv}
  \int_{\R^4} \tilde{g}_{\mu\nu}(y)\,\partial_\sigma \varphi(y)\,dy
  = -\int_{\R^4} D_{\sigma\mu\nu}(y)\,\varphi(y)\,dy
\end{equation}
for all $\varphi \in C_c^\infty(c(U_c))$.

Let $(M,g,T)$ be a smooth four-dimensional Lorentzian manifold equipped
with a continuous timelike vector field $T$ ($g(T,T) < 0$). A \emph{proper
$C^0$ Lorentzian extension} of $(M,g)$ is an isometric smooth open
embedding $\iota \colon M \hookrightarrow M_{\ext}$ into a connected
Hausdorff smooth four-manifold $(M_{\ext}, g_{\ext})$ equipped with a
continuous Lorentzian metric $g_{\ext}$ such that
$\iota(M) \neq M_{\ext}$. It is a \emph{proper $C^0 \cap W^{1,p}_{\loc}$
extension} if $1 \le p < \infty$ and $g_{\ext}$ satisfies
\eqref{eq:weak-deriv} in every smooth chart. Following
Sbierski~\cite{Sbierski2018,Sbierski2026}, the \emph{future timelike
boundary} $\partial^+ \iota(M) \subseteq M_{\ext}$ consists of all points
$p_{\ext} \notin \iota(M)$ for which there exists a smooth curve
$\gamma \colon \R \to M_{\ext}$ with $\gamma(1) = p_{\ext}$ such that
$g_{\ext}(\dot{\gamma}(s),\dot{\gamma}(s)) < 0$ for all $s \in [0,1]$, and
for every $s \in [0,1)$ one has $\gamma(s) = \iota(x(s))$ with
$g_{\ext}(d\iota(T(x(s))), \dot{\gamma}(s)) < 0$. We say $(M,g,T)$ is
\emph{future $C^0 \cap W^{1,p}_{\loc}$-extendible} if it admits a proper
$C^0 \cap W^{1,p}_{\loc}$ extension with $\partial^+ \iota(M) \neq
\emptyset$, and define $S_+(M,g,T)$ by~\eqref{eq:spectrum-def}.

Finally, $(M,g,T)$ has \emph{compact smooth causal diamonds} if for every
pair $x_0, x_1 \in M$, the set of all points lying on smooth
future-directed $g$-timelike curves $\beta \colon \R \to M$ from
$\beta(0) = x_0$ to $\beta(1) = x_1$ has compact closure in $M$.

\subsection{Intrinsic polarized double-null tidal structures}

For two $1$-forms $\alpha, \beta$ at $x \in M$, write their wedge
$2$-form as
$(\alpha \wedge \beta)(u,v) \coloneqq \alpha(u)\beta(v) -
\alpha(v)\beta(u)$, and for a Levi-Civita connection $D$ write
$(D_X \alpha)(Y) = X(\alpha(Y)) - \alpha(D_X Y)$.

\begin{definition}[Intrinsic polarized double-null tidal structure]%
\label{def:tidal-structure}
Let $(M,g,T)$ be a smooth four-dimensional time-oriented Lorentzian
manifold and let $q_{\conn} > 1$. An \emph{intrinsic polarized
double-null tidal structure} on $(M,g,T)$ with connection integrability
exponent $q_{\conn}$ consists of a constant $V_{\max} > 0$, smooth
functions $V_{\opt} \colon M \to (-V_{\max},0)$ and
$U_{\aff} \colon M \to (0,\infty)$, smooth $1$-forms $w_0, e_1, e_2$ on
$M$, a positive lapse function $\lambda \colon M \to (0,\infty)$ bounded
above by a continuous function $\Phi \colon \R \to \R$, measurable
nonnegative functions $H_{\opt}, H_{\conn}, H_{\rem} \colon \R \to
[0,\infty)$, a constant $C_{\opt} \ge 0$, and a nonnegative function
$R_{\low} \colon \R \to [0,\infty)$ continuous on $(-V_{\max},0)$,
satisfying:
\begin{enumerate}[label=\textup{(T\arabic*)},leftmargin=2.8em]
  \item \emph{Semi-orthonormal metric decomposition:} For all $x \in M$
    and $u,v \in T_x M$,
    \[
      g_x(u,v) = w_0(u)\,dV_{\opt}(v) + dV_{\opt}(u)\,w_0(v)
        + e_1(u)e_1(v) + e_2(u)e_2(v).
    \]
  \item \emph{Collinear outgoing null $1$-form and bounded lapse:} For all
    $x \in M$, $w_0 = -\lambda(x)\,dU_{\aff}$ with
    $0 < \lambda(x) \le \Phi(U_{\aff}(x))$, and $dV_{\opt}(u) > 0$ on
    every future-directed $g$-timelike vector $u \in T_x M$.
  \item \emph{Future completeness away from $\{V_{\opt}=0\}$:} For any
    $\tau_0, \delta > 0$, any $C_{\spd} \in \R$, and any $C^1$ curve
    $\sigma \colon (0,\tau_0] \to M$ such that for all
    $s \in (0,\tau_0]$,
    $V_{\opt}(\sigma(\tau_0)) \le V_{\opt}(\sigma(s)) \le -\delta$,
    $U_{\aff}(\sigma(\tau_0)) \le U_{\aff}(\sigma(s)) \le
    U_{\aff}(\sigma(\tau_0)) + C_{\spd}\tau_0$, and
    \[
      |dV_{\opt}(\dot{\sigma}(s))| + |dU_{\aff}(\dot{\sigma}(s))|
      + |e_1(\dot{\sigma}(s))| + |e_2(\dot{\sigma}(s))| \le C_{\spd},
    \]
    the limit $\lim_{s \downarrow 0} \sigma(s)$ exists in $M$.
  \item \emph{Ray ODE bounds:} $H_{\opt} \in L^1(-V_{\max},0)$, and for
    every Levi-Civita connection $D$ of $g$ and every differentiable
    future-directed $g$-timelike vector field $X$ at $x \in M$,
    \begin{align*}
      |(D_X dU_{\aff})(X)| &\le dU_{\aff}(X)\Bigl(H_{\opt}(V_{\opt}(x))\,dV_{\opt}(X)
        + \frac{C_{\opt}}{U_{\aff}(x)^2}\,dU_{\aff}(X)\Bigr), \\
      |(D_X dV_{\opt})(X)| &\le dV_{\opt}(X)\Bigl(H_{\opt}(V_{\opt}(x))\,dV_{\opt}(X)
        + C_{\opt}\,dU_{\aff}(X)\Bigr).
    \end{align*}
  \item \emph{Dual-exponent band-uniform connection bounds:}
    $H_{\conn} \in L^{q_{\conn}}(-V_{\max},0)$, and for every band
    $0 < U_1 \le U_2$ there exists $C_{\band} \ge 0$ such that whenever
    $U_{\aff}(x) \in [U_1, U_2]$ and $X, Y$ are vector fields with $Y$
    differentiable at $x$, writing
    $N(v) \coloneqq |dV_{\opt}(v)| + |dU_{\aff}(v)| + |e_1(v)| + |e_2(v)|$,
    \begin{multline*}
      |(D_X dV_{\opt})(Y)| + |(D_X dU_{\aff})(Y)|
      + |(D_X e_1)(Y)| + |(D_X e_2)(Y)| \\
      \le C_{\band}\bigl(1 + H_{\conn}(V_{\opt}(x))\bigr)\,N(X_x)\,N(Y_x).
    \end{multline*}
  \item \emph{Polarized $8$-term lowered Riemann decomposition and
    one-signed tidal lower bound:} $H_{\rem} \in L^1(-V_{\max},0)$, and for
    every band $0 < U_1 \le U_2$ there exist constants $c_{\low,\band} > 0$
    and $C_{\rem,\band} \ge 0$ such that at every $x \in M$ with
    $U_{\aff}(x) \in [U_1, U_2]$ there exist scalars
    $R_{0101}, R_{0202}, R_{0303}, R_{1313}, R_{2323}, R_{0212}, R_{0313}
    \in \R$ obeying
    \begin{align}
      c_{\low,\band}\,R_{\low}(V_{\opt}(x)) &\le R_{1313}, \label{eq:tidal-lower} \\
      |R_{0101}| + |R_{0202}| + |R_{0303}| + |R_{2323}|
      + |R_{0212}| + |R_{0313}| &\le C_{\rem,\band}\,H_{\rem}(V_{\opt}(x)),
      \label{eq:rem-upper}
    \end{align}
    and the lowered Riemann tensor
    $R_x(u_1,u_2,u_3,u_4) = g_x(R(u_1,u_2)u_3, u_4)$ decomposes as
    \begin{equation}\label{eq:R-decomp}
    \begin{aligned}
      R_x &= R_{0101}\,(w_0\wedge dV_{\opt})^{\otimes 2}
        + R_{0202}\,(w_0\wedge e_1)^{\otimes 2}
        + R_{0303}\,(w_0\wedge e_2)^{\otimes 2} \\
      &\quad - R_{1313}\,(dV_{\opt}\wedge e_1)^{\otimes 2}
        + R_{1313}\,(dV_{\opt}\wedge e_2)^{\otimes 2}
        + R_{2323}\,(e_1\wedge e_2)^{\otimes 2} \\
      &\quad + R_{0212}\,\bigl((w_0\wedge e_1)\otimes(dV_{\opt}\wedge e_1)
        + (dV_{\opt}\wedge e_1)\otimes(w_0\wedge e_1)\bigr) \\
      &\quad + R_{0313}\,\bigl((w_0\wedge e_2)\otimes(dV_{\opt}\wedge e_2)
        + (dV_{\opt}\wedge e_2)\otimes(w_0\wedge e_2)\bigr).
    \end{aligned}
    \end{equation}
\end{enumerate}
\end{definition}

Note that in~\eqref{eq:R-decomp}, the incoming tidal block is traceless
($R_{1212} = -R_{1313}$) and polarized (no cross-polarization
$R_{1213}$), matching the structure of polarized double-null vacuum
metrics, while no symmetry or vacuum equation is assumed globally on
$(M,g)$ or on any extension $(M_{\ext},g_{\ext})$.

\section{Boundary Chart, Boost Algebra, and Shifted-Graph Regularity}%
\label{sec:core-tools}

\subsection{First-exit Lipschitz boundary graph chart}

Let $\eta_{\mathrm{Mink}} = \diag(-1,1,1,1)$ be the Minkowski metric
matrix. For $f \colon \R^3 \to \R$ and $r, h > 0$, define the open and
closed under-graph collars
\begin{align*}
  U_{\col}(f,r,h) &\coloneqq \{(y_0,y') \in \R \times \R^3 :
    \|y'\| < r,\; f(y') - h < y_0 < f(y')\}, \\
  K_{\col}(f,r,h) &\coloneqq \{(y_0,y') \in \R \times \R^3 :
    \|y'\| \le r,\; f(y') - h \le y_0 \le f(y')\}.
\end{align*}

\begin{proposition}[First-exit $2$-Lipschitz boundary graph chart]%
\label{prop:first-exit}
Let $\iota \colon (M,g) \hookrightarrow (M_{\ext},g_{\ext})$ be a proper
$C^0$ Lorentzian extension of a smooth four-dimensional time-oriented
spacetime $(M,g,T)$ with compact smooth causal diamonds, and let
$p_{\ext} \in \partial^+\iota(M)$. Then there exist a smooth chart
$c \colon U_c \to \R^4$ around $p_{\ext}$ with $c(p_{\ext}) = 0$, constants
$R_0, r, \tau_0 > 0$, and a global $2$-Lipschitz function $f \colon \R^3
\to \R$ with $f(0) = 0$ such that:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
  \item $B(0,R_0) \subseteq c(U_c)$, $\tilde{g}(0) = \eta_{\mathrm{Mink}}$,
    and for all $y \in B(0,R_0)$ and $a,b \in \{0,1,2,3\}$,
    $|\tilde{g}_{ab}(y) - (\eta_{\mathrm{Mink}})_{ab}| \le 1/500$,
    $|\tilde{g}^{ab}(y) - (\eta_{\mathrm{Mink}})_{ab}| \le 1/500$, and
    $\det \tilde{g}(y) \neq 0$.
  \item $K_{\col}(f, r, 2\tau_0) \subseteq B(0,R_0)$ and
    $U_{\col}(f, r, 2\tau_0) \subseteq c(\iota(M) \cap U_c)$.
  \item For every $y' \in \overline{B}(0,r)$, the graph point
    $(f(y'), y')$ lies in $B(0,R_0)$ and
    $c^{-1}(f(y'),y') \notin \iota(M)$.
  \item On $U_{\col}(f, r, 2\tau_0)$, the coordinate vector field
    $\partial_{y_0}$ is future-directed with respect to $d\iota(T)$:
    $g_{\ext}(d\iota(T), \partial_{y_0}) < 0$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof sketch]
Pick a smooth $g_{\ext}$-timelike curve $\gamma \colon \R \to M_{\ext}$
witnessing $p_{\ext} = \gamma(1) \in \partial^+\iota(M)$. Applying a
Gram--Schmidt orthonormalization of $g_{\ext}$ at $p_{\ext}$ aligned with
$\dot{\gamma}(1)$ and composing a smooth chart with the resulting linear
isomorphism produces a chart $c$ with $c(p_{\ext}) = 0$,
$\tilde{g}(0) = \eta_{\mathrm{Mink}}$, and
$F'(1) = c_{\mathrm{vel}}\,\partial_{y_0}$ ($c_{\mathrm{vel}} > 0$), where
$F \coloneqq c \circ \gamma$. Continuity of $\tilde{g}$ and $\tilde{g}^{-1}$
yields~(i) on a sufficiently small ball $B(0,R_0)$. Inside $B(0,R_0)$, any
smooth curve $\alpha(t) = (t, x(t))$ with spatial slope
$\|\dot{x}(t)\| \le 3/4$ is strictly $g_{\ext}$-timelike (since
$\tilde{g}_{00} \le -1 + 1/500$ while all other entries stay within
$1/500$ of $\eta_{\mathrm{Mink}}$). Moreover, if such a curve lies inside
$c(\iota(M))$ and $\partial_{y_0}$ is future-directed with respect to
$d\iota(T)$ at its initial endpoint, then continuity and nonvanishing of
$g_{\ext}(d\iota(T), \dot{\alpha})$ force $\alpha$ to be future-directed
throughout.

Because $F(1) = 0$ and $F'(1) = c_{\mathrm{vel}}\,\partial_{y_0}$, choose
$\delta_s > 0$ small enough that for all $s \in [1-\delta_s, 1)$,
$F(s) \in B(0,R_0/4)$, $\|F'(s) - c_{\mathrm{vel}}\,\partial_{y_0}\| \le
\frac{1}{32}c_{\mathrm{vel}}$ (hence $\|F'(s)'\| \le \frac{1}{31}F'(s)^0$
and, by the mean value theorem, $\|F(s)'\| \le \frac{1}{31}(-F(s)^0)$), and
$\partial_{y_0}$ is future-directed at $F(s)$. Set
$s_{\mathrm{anc}} \coloneqq 1 - \delta_s$ and
$h_0 \coloneqq -F(s_{\mathrm{anc}})^0 / 4 > 0$, so that $4h_0 < R_0/4$,
$F(s_{\mathrm{anc}})^0 = -4h_0$, and
$\|F(s_{\mathrm{anc}})'\| \le \frac{4}{31}h_0$. By the intermediate value
theorem, pick $s_{\mathrm{base}} \in (s_{\mathrm{anc}}, 1)$ with
$F(s_{\mathrm{base}})^0 = -h_0$ and
$\|F(s_{\mathrm{base}})'\| \le \frac{1}{31}h_0$, and write
$q_{\mathrm{base}} \coloneqq F(s_{\mathrm{base}}) \in c(\iota(M))$.

The boundary graph is constructed in two local steps from a common
\emph{fixed-endpoint homotopy no-exit principle}: if two smooth curves
$\beta_0, \alpha_1 \colon [0,1] \to B(0,R_0)$ of spatial slope $\le 3/4$
share fixed endpoints $c(\iota(x_0)), c(\iota(x_1))$ where $\partial_{y_0}$
is future-directed at $x_0$, and $\beta_0([0,1]) \subset c(\iota(M))$, then
the linear homotopy $(1-s)\beta_0 + s\alpha_1$ remains inside $B(0,R_0)$
with spatial slope $\le 3/4$ and stays inside $c(\iota(M))$ for all
$s \in [0,1]$; indeed, if a first exit parameter existed, the preimages of
the preceding interior curves would lie in a compact smooth causal diamond
of $M$ between $x_0$ and $x_1$, preventing convergence to
$\partial c(\iota(M))$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
  \item \emph{Restricted lower-cone inclusion:} Let $(z_0, z')$ satisfy
    $-h_0 \le z_0 < 0$, $\|z'\| \le h_0/8$, and $2\|z'\| < -z_0$. Choose
    $s_{\mathrm{top}} \in (s_{\mathrm{anc}}, 1)$ close enough to~$1$ that
    $-t_{\mathrm{top}} \coloneqq -F(s_{\mathrm{top}})^0 <
    \min\bigl((-z_0 - 2\|z'\|)/4,\, -z_0/2\bigr)$. Then both legs of the
    three-point broken spatial line from
    $F(s_{\mathrm{anc}}) = (-4h_0, F(s_{\mathrm{anc}})')$ through
    $(z_0, z')$ to $F(s_{\mathrm{top}}) = (t_{\mathrm{top}}, F(s_{\mathrm{top}})')$
    have slope $\le 5/8$: the lower leg has slope at most
    $(h_0/8 + \frac{4}{31}h_0)/(3h_0) < 5/8$, and the upper leg satisfies
    $(\frac{1}{31}(-t_{\mathrm{top}}) + \|z'\|)/(t_{\mathrm{top}} - z_0)
    \le 5/8$. Smoothing the corner yields a smooth curve $\alpha_1$ in
    $B(0,R_0)$ of slope $\le 3/4$ passing through $(z_0, z')$ and sharing
    endpoints $F(s_{\mathrm{anc}}), F(s_{\mathrm{top}})$ with the stem
    segment $\beta_0 = F|_{[s_{\mathrm{anc}}, s_{\mathrm{top}}]} \subset
    c(\iota(M))$. By the homotopy no-exit principle,
    $(z_0, z') \in c(\iota(M))$.
  \item \emph{Local $2$-Lipschitz comparison with common lower anchor:}
    Set $r = \tau_0 \coloneqq h_0/64$. Suppose
    $-h_0/8 \le z_0, T_{\mathrm{hi}} \le h_0/8$,
    $\|y'_1\|, \|y'_2\| \le r$, $z_0 + 2\|y'_2 - y'_1\| < T_{\mathrm{hi}}$,
    and $[-h_0/4, T_{\mathrm{hi}}] \times \{y'_2\} \subset c(\iota(M))$.
    Because the compact vertical segment
    $[-h_0/4, T_{\mathrm{hi}}] \times \{y'_2\}$ lies in the open set
    $c(\iota(M))$, it admits an open $\varepsilon_{\mathrm{seg}}$-thickening
    inside $c(\iota(M))$. Smoothing the broken line from the common anchor
    $q_{\mathrm{base}} = (-h_0, F(s_{\mathrm{base}})')$ through
    $(-h_0/4, y'_2)$ to $(T_{\mathrm{hi}}, y'_2)$ within
    $\min(\varepsilon_{\mathrm{seg}}/2, h_0/64)$ produces a smooth curve
    $\beta_0 \subset B(0,R_0)$ of slope $\le 3/4$ whose lower part on
    $[-h_0, -h_0/4]$ stays in the lower cone of~(a) and whose upper part
    stays in the $\varepsilon_{\mathrm{seg}}$-thickening, so
    $\beta_0([0,1]) \subset c(\iota(M))$. Similarly, smoothing the broken
    line from $q_{\mathrm{base}}$ through $(z_0, y'_1)$ to
    $(T_{\mathrm{hi}}, y'_2)$ yields a smooth curve $\alpha_1 \subset
    B(0,R_0)$ through $(z_0, y'_1)$ with the same fixed endpoints
    $q_{\mathrm{base}}$ and $(T_{\mathrm{hi}}, y'_2)$, whose lower leg has
    slope at most $(h_0/64 + \frac{1}{31}h_0)/(\frac{7}{8}h_0) < 5/8$ and
    whose upper leg has slope $< 1/2 < 5/8$, hence slope $\le 3/4$ after
    smoothing. Homotopy no-exit then gives $(z_0, y'_1) \in c(\iota(M))$.
\end{enumerate}

For each $y' \in \overline{B}(0,r)$, define the compact exit set
$E(y') \coloneqq \{t \in [-h_0/4, h_0/8] : (t, y') \notin c(\iota(M))\}$
and set $f_0(y') \coloneqq \inf E(y')$. For every
$T_{\mathrm{hi}} \in (2\|y'\|, h_0/8]$, if
$[-h_0/4, T_{\mathrm{hi}}] \times \{y'\} \subset c(\iota(M))$, applying~(b)
with $(z_0, y'_1) = (0,0)$ would give $0 = c(p_{\ext}) \in c(\iota(M))$, a
contradiction; thus $E(y')$ is nonempty with $f_0(y') \in E(y')$ and
$f_0(y') \le 2\|y'\|$. Conversely, step~(a) contains
$[-h_0/4, -2\|y'\|) \times \{y'\}$, giving $-2\|y'\| \le f_0(y')$ (in
particular $f_0(0) = 0$) and
$[-h_0/4, f_0(y')) \times \{y'\} \subset c(\iota(M))$. Applying~(b) to any
$y'_1, y'_2 \in \overline{B}(0,r)$ with $T_{\mathrm{hi}} \uparrow f_0(y'_2)$
yields $f_0(y'_1) \ge f_0(y'_2) - 2\|y'_2 - y'_1\|$; by symmetry $f_0$ is
$2$-Lipschitz on $\overline{B}(0,r)$. Extending $f_0$ globally to a
$2$-Lipschitz function $f \colon \R^3 \to \R$ (via McShane--Whitney
extension) and observing that
$f(y') - 2\tau_0 \ge -2r - 2\tau_0 = -h_0/16 > -h_0/4$ on $\overline{B}(0,r)$
yields~(ii)--(iii). Finally, every point $(y_0, y') \in U_{\col}(f,r,2\tau_0)$
connects inside $c(\iota(M))$ along its vertical segment down to
$(-h_0/4, y')$ and thence inside the lower cone of~(a) to $q_{\mathrm{base}}$;
since $g_{\ext}(d\iota(T), \partial_{y_0})$ is continuous, nonvanishing
(both vectors are timelike), and negative at $q_{\mathrm{base}}$, it stays
negative throughout $U_{\col}(f,r,2\tau_0)$, establishing~(iv).
\end{proof}

\subsection{Boost-invariant null bivector algebra and \texorpdfstring{$(1+q)^{-4}$}{boost} damping}

Fix a symmetric invertible $4\times 4$ matrix $G$ whose inverse
$G^{-1} = (G^{ab})$ satisfies
$|G^{ab} - (\eta_{\mathrm{Mink}})_{ab}| \le 1/500$ for all $a,b$, with
$-2 \le G_{00} < 0$. Suppose four covectors $w_0, \xi, e_1, e_2 \in \R^4$
decompose $G$ as
\begin{equation}\label{eq:G-decomp}
  G_{ab} = w_{0,a}\xi_b + \xi_a w_{0,b} + e_{1,a} e_{1,b} + e_{2,a} e_{2,b}.
\end{equation}
Writing $C$ for the $4\times 4$ matrix with rows $(w_0,\xi,e_1,e_2)$ and
$J$ for the semi-orthonormal Gram matrix with $J_{01}=J_{10}=J_{22}=J_{33}=1$
and all other entries zero, we have $G = C^\top J C$ and $J^2 = I_4$, which
automatically forces $C G^{-1} C^\top = J$: that is, $w_0$ and $\xi$ are
$G^{-1}$-null with $G^{-1}(w_0,\xi) = 1$, $e_1, e_2$ are
$G^{-1}$-orthonormal and $G^{-1}$-orthogonal to $\xi$.

Assume $\xi_0 > 0$. Define the \emph{spatial gauge shifts}
$\hat{e}_A \coloneqq e_A - (e_{A,0}/\xi_0)\xi$ ($A \in \{1,2\}$), the
\emph{normalized incoming null bivectors}
\begin{equation}\label{eq:norm-bivector}
  (\widehat{W}_A)_{ab}
  \coloneqq \xi_0^{-1}\bigl(\xi_b e_{A,a} - \xi_a e_{A,b}\bigr)
  = \xi_0^{-1}\bigl(\xi_b \hat{e}_{A,a} - \xi_a \hat{e}_{A,b}\bigr),
\end{equation}
and the \emph{relative screen boost scalar}
$q \coloneqq (e_{1,0}/\xi_0)^2 + (e_{2,0}/\xi_0)^2 \ge 0$. Note the key
gauge cancellation in~\eqref{eq:norm-bivector}: subtracting a multiple of
$\xi$ leaves $\xi \wedge e_A$ invariant while forcing $\hat{e}_{A,0} = 0$.
Write $\|W\|_{\Frob}^2 = \sum_{a,b} W_{ab}^2$ and
$\langle W, B \rangle_{\Frob} = \sum_{a,b} W_{ab} B_{ab}$ for the
Euclidean Frobenius inner product on $4\times 4$ matrices.

\begin{lemma}[Boost-invariant null bivector bounds]\label{lem:boost-bivectors}
Under the $(1/500)$-nearly-Minkowski hypothesis on $G^{-1}$ and the
$G^{-1}$-pairing relations implied by~\eqref{eq:G-decomp} with
$\xi_0 \neq 0$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
  \item Every $G^{-1}$-null covector $\alpha \in \R^4$ satisfies
    $\frac{125}{63}\alpha_0^2 \le \sum_{a=0}^{3} \alpha_a^2
    \le \frac{125}{62}\alpha_0^2$; in particular $|\alpha_a| \le 2|\alpha_0|$.
  \item For $A \in \{1,2\}$, $\hat{e}_A$ satisfies $\hat{e}_{A,0} = 0$,
    $|\hat{e}_{A,a}| \le 2$, and the normalized null bivectors obey
    \[
      \frac{39}{10} \le \|\widehat{W}_A\|_{\Frob}^2 \le \frac{41}{10},
      \qquad
      \bigl|\langle \widehat{W}_1, \widehat{W}_2 \rangle_{\Frob}\bigr|
      \le \frac{1}{20},
    \]
    and consequently
    \begin{equation}\label{eq:principal-30}
      \|\widehat{W}_1\|_{\Frob}^4 + \|\widehat{W}_2\|_{\Frob}^4
      - 2\,\langle \widehat{W}_1, \widehat{W}_2 \rangle_{\Frob}^2
      \ge 30.
    \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), expanding $0 = G^{ab}\alpha_a\alpha_b$ against
$\eta_{\mathrm{Mink}}^{ab}\alpha_a\alpha_b = -2\alpha_0^2 + \sum_a \alpha_a^2$
and using $|\sum_{a,b} (G^{ab} - \eta_{\mathrm{Mink}}^{ab})\alpha_a\alpha_b|
\le \frac{1}{500}(\sum_a |\alpha_a|)^2 \le \frac{4}{500}\sum_a \alpha_a^2
= \frac{1}{125}\sum_a \alpha_a^2$ gives
$(1 - \frac{1}{125})\sum_a \alpha_a^2 \le 2\alpha_0^2 \le
(1 + \frac{1}{125})\sum_a \alpha_a^2$, which rearranges to
$\frac{125}{63}\alpha_0^2 \le \sum_a \alpha_a^2 \le \frac{125}{62}\alpha_0^2$.

For~(ii), because $\xi$ is $G^{-1}$-null and $G^{-1}$-orthogonal to $e_A$,
the shifted covectors $\hat{e}_1, \hat{e}_2$ remain $G^{-1}$-orthonormal
and $G^{-1}$-orthogonal to $\xi$ while satisfying $\hat{e}_{A,0} = 0$.
Comparing $G^{-1}(\hat{e}_A, \hat{e}_A) = 1$,
$G^{-1}(\hat{e}_1, \hat{e}_2) = 0$, and $G^{-1}(\xi, \hat{e}_A) = 0$ against
$\eta_{\mathrm{Mink}}$ yields tight Euclidean bounds on $\|\hat{e}_A\|_2^2$,
$|\langle \hat{e}_1, \hat{e}_2 \rangle_2|$, and
$|\langle \xi/\xi_0, \hat{e}_A \rangle_2|$ completely independent of the
boost $q$. Substituting these into the Lagrange identity
$\langle \widehat{W}_A, \widehat{W}_B \rangle_{\Frob}
= 2\bigl(\|\xi/\xi_0\|_2^2 \langle \hat{e}_A, \hat{e}_B \rangle_2
- \langle \xi/\xi_0, \hat{e}_A \rangle_2 \langle \xi/\xi_0, \hat{e}_B \rangle_2\bigr)$
yields $39/10 \le \|\widehat{W}_A\|_{\Frob}^2 \le 41/10$ and
$|\langle \widehat{W}_1, \widehat{W}_2 \rangle_{\Frob}| \le 1/20$.
Finally, $2(39/10)^2 - 2(1/20)^2 = 3042/100 - 1/200 = 6083/200 > 30$,
proving~\eqref{eq:principal-30}.
\end{proof}

\begin{proposition}[Pointwise $(1+q)^{-4}$-damped curvature lower bound]%
\label{prop:boost-lower}
Assume the hypotheses of Lemma~\ref{lem:boost-bivectors}, together with
$0 < b_{\min} \le \xi_0 \le b_{\max}$ and $-2 \le G_{00} < 0$. Suppose a
$4$-tensor $R_{abcd}$ satisfies the polarized $8$-term decomposition
\eqref{eq:R-decomp} in terms of $(w_0,\xi,e_1,e_2)$ with $R_{1313} \ge 0$.
Define the boost-uniform remainder constant
\begin{equation}\label{eq:rem-const}
  C_{\mathrm{boost}}(b_{\min}, b_{\max})
  \coloneqq 1200\,\bigl(1 + b_{\min}^{-1} + b_{\max}\bigr)^4.
\end{equation}
Then the Euclidean contraction against the $(1+q)^{-4}$-damped test tensor
$(1+q)^{-4}(\widehat{W}_2 \otimes \widehat{W}_2 - \widehat{W}_1 \otimes
\widehat{W}_1)$ obeys, uniformly for all $q \in [0,\infty)$,
\begin{equation}\label{eq:boost-lower-bound}
\begin{aligned}
  &\frac{30\,\xi_0^2}{(1+q)^4}\,R_{1313}
  - C_{\mathrm{boost}}(b_{\min}, b_{\max})\,
    \bigl(|R_{0101}| + |R_{0202}| + |R_{0303}| + |R_{2323}|
      + |R_{0212}| + |R_{0313}|\bigr) \\
  &\qquad\qquad \le \sum_{a,b,c,d=0}^{3}
    \frac{(\widehat{W}_2)_{ab}(\widehat{W}_2)_{cd}
      - (\widehat{W}_1)_{ab}(\widehat{W}_1)_{cd}}{(1+q)^4}\,R_{abcd}.
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Since $(\xi \wedge e_A)_{ab} = -\xi_0 (\widehat{W}_A)_{ab}$, the two
principal incoming tidal terms in~\eqref{eq:R-decomp} contract against
$\widehat{W}_2 \otimes \widehat{W}_2 - \widehat{W}_1 \otimes \widehat{W}_1$
to
\[
  \xi_0^2 R_{1313}\Bigl(
    \|\widehat{W}_1\|_{\Frob}^4 + \|\widehat{W}_2\|_{\Frob}^4
    - 2\,\langle \widehat{W}_1, \widehat{W}_2 \rangle_{\Frob}^2
  \Bigr) \ge 30\,\xi_0^2\,R_{1313}
\]
by~\eqref{eq:principal-30} and $R_{1313} \ge 0$. For the six non-principal
terms, set $M_b = 1 + b_{\min}^{-1} + b_{\max} \ge 1$. Because
$\xi_0 \le M_b$ and $\xi_0^{-1} \le M_b$, Lemma~\ref{lem:boost-bivectors}(i)
gives $\|\xi\|_2^2 \le \frac{125}{62}\xi_0^2 \le 3 M_b^2$. From
\eqref{eq:G-decomp} at $(0,0)$,
$2 w_{0,0}\xi_0 = G_{00} - e_{1,0}^2 - e_{2,0}^2 < 0$, so
$0 < -w_{0,0} = (-G_{00})/(2\xi_0) + (\xi_0/2)q \le M_b(1 + q/2) \le
M_b(1+q)$, and Lemma~\ref{lem:boost-bivectors}(i) applied to the null
covector $w_0$ gives $\|w_0\|_2^2 \le \frac{125}{62}w_{0,0}^2 \le
3 M_b^2(1+q)^2$. For $e_A = \hat{e}_A + (e_{A,0}/\xi_0)\xi$, the
inequality $(x+y)^2 \le 2x^2 + 2y^2$ together with $\|\hat{e}_A\|_2^2 \le
\frac{125}{124} \le 4$ and $(e_{A,0}/\xi_0)^2 \le q$ gives
$\|e_A\|_2^2 \le 2\|\hat{e}_A\|_2^2 + 2 q\|\xi\|_2^2 \le
8 M_b^2(1+q)$.

Using $\|u \wedge v\|_{\Frob}^2 \le 2\|u\|_2^2 \|v\|_2^2$ and
$1 \le (1+q)$, each of the six simple wedge bivectors satisfies
$\|B\|_{\Frob} \le K_B M_b^2(1+q)^2$ with explicit constants:
$K_{w_0\wedge\xi} = 5$ (since $2\cdot 3\cdot 3 = 18 \le 25$),
$K_{w_0\wedge e_A} = 7$ (since $2\cdot 3\cdot 8 = 48 \le 49$),
$K_{\xi\wedge e_A} = 7$ (since $2\cdot 3\cdot 8 = 48 \le 49$), and
$K_{e_1\wedge e_2} = 12$ (since $2\cdot 8\cdot 8 = 128 \le 144$).
By Cauchy--Schwarz and $\|\widehat{W}_A\|_{\Frob}^2 \le 41/10$, any pair of
bivectors $B_1, B_2$ obeys
\[
  \bigl|\langle \widehat{W}_2, B_1 \rangle_{\Frob}
        \langle \widehat{W}_2, B_2 \rangle_{\Frob}
      - \langle \widehat{W}_1, B_1 \rangle_{\Frob}
        \langle \widehat{W}_1, B_2 \rangle_{\Frob}\bigr|
  \le \frac{41}{5}\,\|B_1\|_{\Frob}\,\|B_2\|_{\Frob}.
\]
Multiplying by $(1+q)^{-4}$ cancels $(1+q)^4$ completely, and every
diagonal block coefficient is bounded by
$\frac{41}{5}\cdot 12^2 = 1180.8 < 1200$ while each symmetric mixed block
($R_{0212}, R_{0313}$, contributing two identical pairings) has
coefficient bounded by $2\cdot \frac{41}{5}\cdot 7\cdot 7 = 803.6 < 1200$.
This establishes~\eqref{eq:boost-lower-bound} with
$C_{\mathrm{boost}}(b_{\min}, b_{\max}) = 1200 M_b^4$.
\end{proof}

\subsection{Shifted-graph curvature integral and \texorpdfstring{$L^p$}{Lp} regularity}

Given a chart metric $\tilde{g}$, a $4$-index test array
$T_{\test}(y)_{abcd}$, a Lipschitz graph $f \colon \R^3 \to \R$, a smooth
spatial cutoff $\chi \in C_c^\infty(B(0,r))$, and $\tau_0 > 0$, define for
$\tau \in (0,\tau_0)$ the \emph{shifted-graph curvature integral}
\begin{equation}\label{eq:shifted-curv-int}
  \mathcal{I}_{T,\chi}(\tau)
  \coloneqq \int_{\R^3} \chi(y') \biggl(
    \int_{\tau}^{\tau_0}
      \sum_{a,b,c,d=0}^{3}
      T_{\test}(f(y')-s, y')_{abcd}\,
      \widetilde{R}_{abcd}(f(y')-s, y')\,ds
  \biggr) dy',
\end{equation}
where $\widetilde{R}_{abcd}$ is the lowered coordinate Riemann tensor of
$\tilde{g}$ in the chart. Note that~\eqref{eq:shifted-curv-int} is a
Euclidean coordinate component sum against $T_{\test}$.

\begin{theorem}[Shifted-graph $L^p$ curvature regularity, $2 \le p < \infty$]%
\label{thm:shifted-lp}
Let $r, \tau_0 > 0$, $2 \le p < \infty$, and let $q = p/(p-1) \in (1,2]$
be the H\"older conjugate of $p$. Let $f \colon \R^3 \to \R$ be Lipschitz,
$\chi \in C_c^\infty(B(0,r))$, and $U_{\col} = U_{\col}(f,r,2\tau_0)$,
$K_{\col} = K_{\col}(f,r,2\tau_0)$. Suppose that $\tilde{g}$ is smooth on
$U_{\col}$ with $|\tilde{g}_{\mu\nu}| \le C_g$, $|\tilde{g}^{\mu\nu}| \le 2$,
$\det \tilde{g} \neq 0$ on $U_{\col}$, and admits weak chart derivatives
$D_{\sigma\mu\nu} \in L^p(K_{\col})$ in the sense of~\eqref{eq:weak-deriv}
on an open set containing $K_{\col}$. If $T_{\test}$ is $C^1$ on $U_{\col}$
with $|T_{\test,abcd}| \le C_T$ on $U_{\col}$ and
$\partial_e T_{\test,abcd} \in L^q(U_{\col})$ for all
$e,a,b,c,d \in \{0,1,2,3\}$, then
\[
  \tau \longmapsto \mathcal{I}_{T,\chi}(\tau) \in L^p(0,\tau_0).
\]
\end{theorem}

\begin{proof}[Proof outline]
Because $\tilde{g}$ is smooth on the open set $U_{\col}$, its classical
partial derivatives $\partial_\sigma \tilde{g}_{\mu\nu}$ agree a.e.\ on
$U_{\col}$ with the weak derivatives $D_{\sigma\mu\nu}$ and therefore lie
in $L^p(U_{\col})$. Since $p \ge 2$ and $U_{\col}$ has finite volume,
$\partial_\sigma \tilde{g}_{\mu\nu} \in L^2(U_{\col})$ as well; combined
with the uniform bounds on $\tilde{g}$ and $\tilde{g}^{-1}$, every
Christoffel symbol $\Gamma^\lambda_{\mu\nu}$ lies in $L^p(U_{\col}) \cap
L^2(U_{\col})$, and every quadratic term $\Gamma \cdot \Gamma$ lies in
$L^1(U_{\col})$.

Expand the lowered coordinate Riemann tensor as
$\widetilde{R}_{abcd} = \sum_\lambda \tilde{g}_{d\lambda}
(\partial_a \Gamma^\lambda_{bc} - \partial_b \Gamma^\lambda_{ac}) + Q_{abcd}$,
where $Q_{abcd}$ is quadratic in $\Gamma$ and satisfies
$Q_{abcd} \in L^1(U_{\col})$. By Fubini's theorem and the bound
$|T_{\test}| \le C_T$, the quadratic contribution to
$\mathcal{I}_{T,\chi}(\tau)$ is uniformly bounded in $\tau \in (0,\tau_0)$
by $C \|\chi\|_\infty \|Q\|_{L^1(U_{\col})}$, hence belongs to
$L^p(0,\tau_0)$.

For the principal derivative terms $\tilde{g}_{d\lambda} T_{\test,abcd}\,
\partial_a \Gamma^\lambda_{bc}$, perform the volume-preserving shear
change of variables $(s,y') \mapsto (f(y') - s, y')$. For $a = 0$,
$\partial_{y_0} = -\partial_s$, so integrating by parts in $s$ on
$(\tau, \tau_0)$ produces boundary terms at $s = \tau$ and $s = \tau_0$
plus a bulk integral pairing $\Gamma \in L^p(U_{\col})$ against
$\partial_s(\tilde{g}\,T_{\test}) \in L^q(U_{\col})$ (since
$\partial \tilde{g} \in L^p \subseteq L^q$ for $p \ge 2$ and
$\partial T_{\test} \in L^q(U_{\col})$). For spatial indices
$a = j \in \{1,2,3\}$, the chain rule along the Lipschitz graph yields
$\partial_{y_j} = \partial'_{y_j} + (\partial_j f(y'))\,\partial_s$ for
a.e.\ $y'$ (by Rademacher's theorem, with $|\partial_j f| \le \lip(f)$).
Integrating by parts in $y'_j$ (with zero spatial boundary terms because
$\chi \in C_c^\infty(B(0,r))$) and in $s$ on $(\tau,\tau_0)$ expresses the
entire derivative part of $\mathcal{I}_{T,\chi}(\tau)$ as the sum of:
\begin{itemize}[leftmargin=1.8em]
  \item bulk integrals pairing $L^p(U_{\col})$ against $L^q(U_{\col})$,
    which are uniformly bounded in $\tau$ by H\"older's inequality;
  \item fixed-slice boundary terms at $s = \tau_0$, which are independent
    of $\tau$ and finite because the compact slice
    $\{(f(y') - \tau_0, y') : y' \in \supp\chi\}$ lies strictly inside the
    open collar $U_{\col}(f,r,2\tau_0)$ where $\tilde{g}$, $\Gamma$, and
    $T_{\test}$ are continuous (hence constant in $\tau$ and in
    $L^p(0,\tau_0)$);
  \item moving-slice boundary terms at $s = \tau$ of the form
    $\int_{\R^3} \tilde{\chi}(y')\,\psi(f(y')-\tau, y')\,
    \Gamma^\lambda_{bc}(f(y')-\tau, y')\,dy'$ with bounded $\psi$ and
    $\tilde{\chi} \in L^\infty_c(B(0,r))$.
\end{itemize}
By H\"older's inequality in $y'$ and Fubini's theorem in $(\tau, y')$, the
$L^p(0,\tau_0)$ norm of each moving-slice boundary term is bounded by a
constant multiple of $\|\Gamma^\lambda_{bc}\|_{L^p(U_{\col})} < \infty$.
Hence $\mathcal{I}_{T,\chi} \in L^p(0,\tau_0)$.
\end{proof}

\section{Proof of the Polarized Double-Null Curvature Obstruction}%
\label{sec:obstruction}

We now prove Theorem~\ref{thm:obstruction}. Assume for contradiction that
$(M,g,T)$ admits a proper future $C^0 \cap W^{1,p}_{\loc}$ extension
$\iota \colon (M,g) \hookrightarrow (M_{\ext}, g_{\ext})$ ($2 < p < \infty$,
$q_{\conn} = p/(p-1) \in (1,2)$) with a future boundary point
$p_{\ext} \in \partial^+\iota(M)$. Let $c, R_0, r, \tau_0, f$ be given by
Proposition~\ref{prop:first-exit}, and let $c_{\mathrm{pb}} = c \circ \iota$
be the pullback chart on $M$ over $U_{\col} = U_{\col}(f,r,2\tau_0)$.
Write $\xi_\mu = \partial_\mu(V_{\opt} \circ c_{\mathrm{pb}}^{-1})$ and
$\zeta_\mu = \partial_\mu(U_{\aff} \circ c_{\mathrm{pb}}^{-1})$, and let
$w_{0,\mu}, e_{1,\mu}, e_{2,\mu}$ be the chart components of $w_0, e_1, e_2$
on $U_{\col}$.

\subsection{Positive-measure vertical tube selection}

\begin{proposition}[Uniform positive-measure vertical tube]%
\label{prop:good-tube}
In the setting above, there exist a measurable set
$E_{\good} \subseteq \overline{B}(0, r/2)$ with
$0 < \Vol_3(E_{\good}) < \infty$ and constants
$0 < b_{\min} \le b_{\max}$, $0 < \zeta_{\min} \le \zeta_{\max}$,
$0 < U_{\mathrm{lo}} \le U_{\mathrm{hi}}$, and $Q_{\max} \ge 0$ with
$b_{\min}\tau_0 < V_{\max}$ such that for every $y' \in E_{\good}$ and
every $s \in (0,\tau_0]$, at $y = (f(y') - s, y')$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
  \item $b_{\min} \le \xi_0(y) \le b_{\max}$,
    $\zeta_{\min} \le \zeta_0(y) \le \zeta_{\max}$,
    $U_{\mathrm{lo}} \le U_{\aff}(c_{\mathrm{pb}}^{-1}(y)) \le U_{\mathrm{hi}}$,
    and $q(y) = (e_{1,0}(y)/\xi_0(y))^2 + (e_{2,0}(y)/\xi_0(y))^2 \le Q_{\max}$;
  \item $V_{\opt}(c_{\mathrm{pb}}^{-1}(f(y')-\tau_0, y')) \le -b_{\min}\tau_0$
    and $-b_{\max}\tau \le V_{\opt}(c_{\mathrm{pb}}^{-1}(f(y')-\tau, y'))$
    for all $\tau \in (0,\tau_0)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Because $\partial_\sigma \tilde{g}_{\mu\nu} \in L^p(U_{\col}) \subseteq
L^1(U_{\col})$ and $|\tilde{g}^{\mu\nu}| \le 2$, the coordinate
Christoffel acceleration $\mathcal{A}(y) = \sum_\lambda |\Gamma^\lambda_{00}(y)|$
belongs to $L^1(U_{\col})$. By Fubini's theorem on the sheared collar
$(0,\tau_0] \times \overline{B}(0,r/2)$, for Lebesgue-a.e.\
$y' \in \overline{B}(0,r/2)$ the vertical integral
$I_{\mathcal{A}}(y') \coloneqq \int_0^{\tau_0} \mathcal{A}(f(y')-s, y')\,ds$
is finite. Fix such a vertical $y'$ and consider the smooth future-directed
timelike curve $\gamma_{y'}(t) = c_{\mathrm{pb}}^{-1}(t, y')$ for
$t \in [f(y')-\tau_0, f(y'))$.

Along $\gamma_{y'}$, let $V(t) = V_{\opt}(\gamma_{y'}(t))$,
$U(t) = U_{\aff}(\gamma_{y'}(t))$, $\xi_0(t) = \dot{V}(t) > 0$ (by
\textup{(T2)} and Proposition~\ref{prop:first-exit}(iv)), and
$\zeta_0(t) = \dot{U}(t)$. From \textup{(T1)}--\textup{(T2)} at $(0,0)$,
$2(-\lambda\zeta_0)\xi_0 + e_{1,0}^2 + e_{2,0}^2 = \tilde{g}_{00} < 0$,
which forces $\zeta_0(t) > 0$ and the algebraic boost bound
\begin{equation}\label{eq:boost-collinear}
  q = \Bigl(\frac{e_{1,0}}{\xi_0}\Bigr)^2
    + \Bigl(\frac{e_{2,0}}{\xi_0}\Bigr)^2
    \le \frac{2\lambda\zeta_0}{\xi_0}
    \le \frac{2\,\Phi(U)\,\zeta_0}{\xi_0}.
\end{equation}
Since $\ddot{V} = (D_{\partial_0} dV_{\opt})(\partial_0) +
\sum_\lambda \Gamma^\lambda_{00}\,\xi_\lambda$ and
$|\xi_\lambda| \le 2\xi_0$ by Lemma~\ref{lem:boost-bivectors}(i),
hypothesis~\textup{(T4)} implies
\[
  \Bigl|\frac{d}{dt}\log\xi_0(t)\Bigr|
  \le H_{\opt}(V(t))\,\dot{V}(t) + C_{\opt}\,\dot{U}(t)
    + 2\mathcal{A}(t,y'),
\]
and analogously, since $|\zeta_\lambda| \le 2\zeta_0$,
\[
  \Bigl|\frac{d}{dt}\log\zeta_0(t)\Bigr|
  \le H_{\opt}(V(t))\,\dot{V}(t)
    + \frac{C_{\opt}}{U(t)^2}\,\dot{U}(t) + 2\mathcal{A}(t,y').
\]
Integrating the second inequality from $t_0 = f(y') - \tau_0$ to any
$t \in [t_0, f(y'))$ using $\int H_{\opt}(V)\,\dot{V}\,dt \le
\|H_{\opt}\|_{L^1(-V_{\max},0)}$ and
$\int \frac{\dot{U}}{U^2}\,dt \le U(t_0)^{-1}$ yields two-sided uniform
bounds on $\log \zeta_0(t)$ along the entire vertical $\gamma_{y'}$!
In particular, $\zeta_0(t)$ is bounded above and below by positive
constants depending only on $y'$, so $U(t)$ stays in a compact interval
$[U(t_0), U(t_0) + M_U(y')\tau_0] \subset (0,\infty)$. Plugging this finite
total variation of $U$ into the $\log\xi_0$ inequality yields two-sided
positive bounds on $\xi_0(t)$ along $\gamma_{y'}$, and
\eqref{eq:boost-collinear} then bounds $q(t)$ uniformly along $\gamma_{y'}$.

Next, we verify that $\lim_{t \uparrow f(y')} V(t) = 0$. Since $V(t)$ is
strictly increasing and bounded above by $0$, the limit $V_* = \lim_{t
\uparrow f(y')} V(t) \le 0$ exists. If $V_* < 0$, then setting
$\delta = -V_*/2 > 0$ and parametrizing $\sigma(s) = \gamma_{y'}(f(y')-s)$
for $s \in (0,\tau_0]$, the uniform bounds on $\xi_0, \zeta_0, q$,
$\Phi(U)$, and $U$ guarantee that
$|dV_{\opt}(\dot{\sigma})| + |dU_{\aff}(\dot{\sigma})| + |e_1(\dot{\sigma})|
+ |e_2(\dot{\sigma})|$ is uniformly bounded on $(0,\tau_0]$. By
hypothesis~\textup{(T3)}, $\lim_{s \downarrow 0} \sigma(s) = x_{\lim}$
exists in $M$, whence $\iota(x_{\lim}) = c^{-1}(f(y'),y') \in \iota(M)$,
contradicting Proposition~\ref{prop:first-exit}(iii). Thus $V_* = 0$,
which together with $b_1(y') \le \dot{V} \le b_2(y')$ gives
$V(f(y')-\tau_0) \le -b_1(y')\tau_0$ and $V(f(y')-\tau) \ge -b_2(y')\tau$.

Finally, for each $n \in \N_{\ge 1}$, let $E_n \subseteq \overline{B}(0,r/2)$
be the set of $y'$ for which the uniform bounds
$1/n \le \xi_0(f(y')-s, y') \le n$,
$1/n \le \zeta_0(f(y')-s, y') \le n$, and
$1/n \le U_{\aff}(c_{\mathrm{pb}}^{-1}(f(y')-s, y')) \le n$ hold for all
rational $s \in \mathbb{Q} \cap (0,\tau_0]$ (and hence for all
$s \in (0,\tau_0]$ by continuity along each vertical). Each $E_n$ is a
countable intersection of measurable sets and therefore measurable, and
$\bigcup_{n \ge 1} E_n$ contains the full-measure subset of
$\overline{B}(0,r/2)$ where $I_{\mathcal{A}}(y') < \infty$. Hence some
$E_{\good} = E_{n_0}$ has strictly positive finite measure; choosing
$Q_{\max}$ from~\eqref{eq:boost-collinear} on $[1/n_0, n_0]$ (and
shrinking $b_{\min} \le 1/n_0$ if necessary so $b_{\min}\tau_0 < V_{\max}$)
yields~(i) and~(ii).
\end{proof}

\subsection{Triple-windowed boost-damped test tensor}

To invoke Theorem~\ref{thm:shifted-lp}, we need a test tensor $T_{\test}$
defined and $C^1$ across the \emph{entire} open collar $U_{\col}$ (not
merely on the measurable tube $E_{\good}$), uniformly bounded on
$U_{\col}$, and having partial derivatives in $L^{q_{\conn}}(U_{\col})$.
Choose a smooth window cutoff $\eta_{[a,b]} \in C^\infty(\R; [0,1])$ equal
to $1$ on $[a,b]$ and supported in $[a/2, 2b]$ for $0 < a \le b$. Using
the parameters from Proposition~\ref{prop:good-tube}, define on $U_{\col}$
\begin{equation}\label{eq:windowed-test}
\begin{aligned}
  T_{\test}(y)_{abcd}
  &\coloneqq \eta_{[\zeta_{\min},\zeta_{\max}]}(\zeta_0(y))^2\,
    \eta_{[U_{\mathrm{lo}}, U_{\mathrm{hi}}]}(U_{\aff}(y))^2\,
    \eta_{[b_{\min}, b_{\max}]}(\xi_0(y))^2 \\
  &\qquad \times
    \frac{(\widehat{W}_2)_{ab}(\widehat{W}_2)_{cd}
      - (\widehat{W}_1)_{ab}(\widehat{W}_1)_{cd}}{(1 + q(y))^4},
\end{aligned}
\end{equation}
where we abbreviate $U_{\aff}(y) = U_{\aff}(c_{\mathrm{pb}}^{-1}(y))$.

\begin{lemma}[Bounds and $L^{q_{\conn}}$ derivative control for $T_{\test}$]%
\label{lem:test-tensor}
The test array $T_{\test}$ in~\eqref{eq:windowed-test} is smooth on
$U_{\col}$ and satisfies:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
  \item $|T_{\test}(y)_{abcd}| \le 20$ for all $y \in U_{\col}$ and
    $a,b,c,d \in \{0,1,2,3\}$.
  \item For every $e,a,b,c,d \in \{0,1,2,3\}$,
    $\partial_e T_{\test,abcd} \in L^{q_{\conn}}(U_{\col})$.
  \item Writing
    $\Phi_{\mathrm{curv}}(y) \coloneqq \sum_{a,b,c,d} T_{\test}(y)_{abcd}
    \widetilde{R}_{abcd}(y)$, there exists a constant $C_{\rem,\tot} \ge 0$
    such that for every $y \in U_{\col}$,
    \begin{equation}\label{eq:phi-everywhere}
      \Phi_{\mathrm{curv}}(y)
      \ge -C_{\rem,\tot}\,\eta_{[b_{\min},b_{\max}]}(\xi_0(y))^2\,
        H_{\rem}(V_{\opt}(y)),
    \end{equation}
    while on the good tube $y = (f(y')-s, y')$ with $y' \in E_{\good}$ and
    $s \in (0,\tau_0]$, setting
    $c_0 \coloneqq 30\,b_{\min}(1 + Q_{\max})^{-4} c_{\low,\band} > 0$
    (with $c_{\low,\band}$ from~\textup{(T6)} on $[U_{\mathrm{lo}}/2,
    2U_{\mathrm{hi}}]$),
    \begin{equation}\label{eq:phi-good-tube}
      \Phi_{\mathrm{curv}}(y)
      \ge c_0\,\xi_0(y)\,R_{\low}(V_{\opt}(y))
        - C_{\rem,\tot}\,\eta_{[b_{\min},b_{\max}]}(\xi_0(y))^2\,
          H_{\rem}(V_{\opt}(y)).
    \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
On the support of $T_{\test}$, the three window cutoffs force
$\xi_0 \in [b_{\min}/2, 2b_{\max}]$,
$\zeta_0 \in [\zeta_{\min}/2, 2\zeta_{\max}]$, and
$U_{\aff} \in [U_{\mathrm{lo}}/2, 2U_{\mathrm{hi}}]$. By
Lemma~\ref{lem:boost-bivectors}(ii), $|(\widehat{W}_A)_{ab}| \le 3$, so
$|(\widehat{W}_2)_{ab}(\widehat{W}_2)_{cd}
- (\widehat{W}_1)_{ab}(\widehat{W}_1)_{cd}| \le 18 \le 20$, giving~(i).
Moreover, by~\eqref{eq:boost-collinear} and continuity of $\Phi$ on the
compact interval $[U_{\mathrm{lo}}/2, 2U_{\mathrm{hi}}]$, the boost scalar
$q$ is uniformly bounded on the support of $T_{\test}$! Hence all coframe
components $w_{0,\mu}, \xi_\mu, \zeta_\mu, e_{1,\mu}, e_{2,\mu}$ and the
frame norm $N(\partial_\mu)$ are uniformly bounded on $\supp(T_{\test})$.

Differentiating~\eqref{eq:windowed-test} via the product and chain rules,
every coordinate partial $\partial_e T_{\test,abcd}$ is supported inside
the triple window and bounded by a constant multiple of
$\sum_{\mu} (|\partial_e \xi_\mu| + |\partial_e \zeta_\mu|
+ |\partial_e e_{1,\mu}| + |\partial_e e_{2,\mu}|) + |\partial_e U_{\aff}|$.
For any $1$-form $\omega \in \{dV_{\opt}, dU_{\aff}, e_1, e_2\}$, we have
$\partial_e \omega_\mu = (D_{\partial_e}\omega)(\partial_\mu)
+ \sum_\lambda \Gamma^\lambda_{e\mu}\omega_\lambda$. On the triple window,
$U_{\aff} \in [U_{\mathrm{lo}}/2, 2U_{\mathrm{hi}}]$, so hypothesis
\textup{(T5)} bounds $|(D_{\partial_e}\omega)(\partial_\mu)| \le C_1
(1 + H_{\conn}(V_{\opt}(y)))$, while the connection term is bounded by
$C_2 \sum_{\lambda} |\Gamma^\lambda_{e\mu}(y)|$. Because $p > 2 > q_{\conn}$
and $U_{\col}$ has finite volume, $\Gamma^\lambda_{e\mu} \in L^p(U_{\col})
\subseteq L^{q_{\conn}}(U_{\col})$. For the $H_{\conn}(V_{\opt}(y))$ term,
on the triple window we have $\xi_0(y) = \partial_{y_0} V_{\opt}(y) \ge
b_{\min}/2 > 0$, so changing variables $v = V_{\opt}(y_0, y')$ along each
vertical fiber in $U_{\col}$ gives
\[
  \int_{U_{\col}} \mathbf{1}_{\{\xi_0 \ge b_{\min}/2\}}\,
    H_{\conn}(V_{\opt}(y))^{q_{\conn}}\,dy
  \le \frac{2}{b_{\min}} \int_{B(0,r)}
    \int_{-V_{\max}}^{0} H_{\conn}(v)^{q_{\conn}}\,dv\,dy' < \infty,
\]
proving~(ii).

For~(iii), apply Proposition~\ref{prop:boost-lower} on the window
$[b_{\min}/2, 2b_{\max}]$ together with~\eqref{eq:tidal-lower} and
\eqref{eq:rem-upper} on the band $[U_{\mathrm{lo}}/2, 2U_{\mathrm{hi}}]$.
Because $R_{1313} \ge c_{\low,\band} R_{\low}(V_{\opt}) \ge 0$ and the
squared cutoffs are nonnegative, dropping the nonnegative principal term
gives~\eqref{eq:phi-everywhere} everywhere on $U_{\col}$ with
$C_{\rem,\tot} = C_{\mathrm{boost}}(b_{\min}/2, 2b_{\max})\,C_{\rem,\band}$.
Along the good tube $E_{\good} \times (0,\tau_0]$, all three window
cutoffs equal~$1$, $\xi_0 \ge b_{\min}$, and $q \le Q_{\max}$, so
$30\xi_0^2(1+q)^{-4} R_{1313} \ge 30 b_{\min}(1+Q_{\max})^{-4} c_{\low,\band}
\xi_0 R_{\low}(V_{\opt}) = c_0 \xi_0 R_{\low}(V_{\opt})$,
yielding~\eqref{eq:phi-good-tube}.
\end{proof}

\subsection{Completion of the proof of the curvature obstruction}

\begin{proof}[Proof of Theorem~\ref{thm:obstruction}]
Choose a smooth spatial cutoff $\chi \in C_c^\infty(B(0,r); [0,1])$ equal
to $1$ on $\overline{B}(0,r/2)$. By Theorem~\ref{thm:shifted-lp} and
Lemma~\ref{lem:test-tensor}(i)--(ii), the shifted-graph curvature integral
$\tau \mapsto \mathcal{I}_{T,\chi}(\tau)$ belongs to $L^p(0,\tau_0)$.

On the other hand, split the $y'$-integral in~\eqref{eq:shifted-curv-int}
into $y' \in E_{\good}$ and $y' \notin E_{\good}$. By
\eqref{eq:phi-everywhere} and~\eqref{eq:phi-good-tube} and the fact that
$\chi \equiv 1$ on $E_{\good} \subseteq \overline{B}(0,r/2)$, we obtain for
every $\tau \in (0,\tau_0)$
\begin{equation}\label{eq:I-lower-split}
  \mathcal{I}_{T,\chi}(\tau)
  \ge c_0 \int_{E_{\good}} \biggl(
    \int_{\tau}^{\tau_0} \xi_0(f(y')-s, y')\,
      R_{\low}\bigl(V_{\opt}(f(y')-s, y')\bigr)\,ds
  \biggr) dy' - E_{\rem},
\end{equation}
where the remainder error
\[
  E_{\rem} \coloneqq C_{\rem,\tot} \int_{B(0,r)} \int_{0}^{\tau_0}
    \eta_{[b_{\min},b_{\max}]}(\xi_0)^2\,H_{\rem}(V_{\opt}(f(y')-s,y'))\,ds\,dy'
\]
is independent of $\tau$ and finite: on the support of
$\eta_{[b_{\min},b_{\max}]}(\xi_0)$ we have
$-\partial_s V_{\opt}(f(y')-s,y') = \xi_0 \ge b_{\min}/2$, so changing
variables $v = V_{\opt}(f(y')-s, y')$ yields
\[
  E_{\rem} \le 2 b_{\min}^{-1} C_{\rem,\tot} \Vol_3(B(0,r))\,
  \|H_{\rem}\|_{L^1(-V_{\max},0)} < \infty.
\]

For each $y' \in E_{\good}$, the smooth function
$s \mapsto V(s) \coloneqq V_{\opt}(f(y')-s, y')$ satisfies
$V'(s) = -\xi_0(f(y')-s,y') < 0$, so by the change-of-variables formula and
Proposition~\ref{prop:good-tube}(ii) (which gives
$V(\tau_0) \le -b_{\min}\tau_0$ and $V(\tau) \ge -b_{\max}\tau$) together
with $R_{\low} \ge 0$, for every $\tau \in (0, (b_{\min}/b_{\max})\tau_0)$,
\[
  \int_{\tau}^{\tau_0} \xi_0(f(y')-s,y')\,R_{\low}(V(s))\,ds
  = \int_{V(\tau_0)}^{V(\tau)} R_{\low}(v)\,dv
  \ge \int_{-b_{\min}\tau_0}^{-b_{\max}\tau} R_{\low}(v)\,dv.
\]
Set $\delta \coloneqq b_{\min}\tau_0 \in (0, V_{\max})$ and substitute
$\sigma = b_{\max}\tau \in (0,\delta)$ (noting $\tau = \sigma/b_{\max} <
\tau_0$ since $b_{\min} \le b_{\max}$). Inserting this into
\eqref{eq:I-lower-split} gives, for every $\sigma \in (0,\delta)$,
\[
  0 \le c_0\,\Vol_3(E_{\good}) \int_{-\delta}^{-\sigma} R_{\low}(v)\,dv
  \le \mathcal{I}_{T,\chi}(\sigma / b_{\max}) + E_{\rem}.
\]
Because $c_0\,\Vol_3(E_{\good}) > 0$ and $\sigma \mapsto
\mathcal{I}_{T,\chi}(\sigma/b_{\max}) + E_{\rem}$ lies in $L^p(0,\delta)$,
it follows that $\sigma \mapsto \int_{-\delta}^{-\sigma} R_{\low}(v)\,dv$
lies in $L^p(0,\delta)$, contradicting~\eqref{eq:Rlow-blowup}.
\end{proof}

\section{Polarized \texorpdfstring{$G_2$}{G2}-Symmetric Vacuum Family and Exact Spectra}%
\label{sec:szekeres}

We now construct and analyze the expanding polarized $G_2$-symmetric pure
Einstein vacuum family $(M_0, g_{p_*,\alpha}, T_0)$ and prove
Theorems~\ref{thm:main1A} and~\ref{thm:main1B}. Throughout this section,
$(p_*,\alpha)$ satisfies either $(p_* > 2,\, \alpha = 0)$ or
$(p_* \ge 2,\, \alpha = 2/p_*)$, and we set
$D_{\epd} \coloneqq (-1,\infty)_u \times (-3/2, 0)_v \supset
(-1,\infty) \times (-1,0)$.

\subsection{EPD kernel superposition, lapse exponent, and exact vacuum}

For any measurable weight $w \colon (0,1) \to [-1,1]$ and exponents
$a, b \in \R$, consider the parametric EPD integral
\begin{equation}\label{eq:epd-int}
  J_{a,b}(u,v)
  \coloneqq \int_0^1 w(c)\,(3 + u + c)^a (c - v)^b\,dc,
  \qquad (u,v) \in D_{\epd}.
\end{equation}
Differentiation under the integral sign shows that $J_{a,b} \in
C^\infty(D_{\epd})$ with $\partial_u J_{a,b} = a\,J_{a-1,b}$ and
$\partial_v J_{a,b} = -b\,J_{a,b-1}$. Using the algebraic identity
\[
  -\frac{1}{2}(3+u+v)(3+u+c)^{-3/2}(c-v)^{-3/2}
  - \frac{1}{2}(3+u+c)^{-3/2}(c-v)^{-1/2}
  + \frac{1}{2}(3+u+c)^{-1/2}(c-v)^{-3/2} = 0
\]
(since $(3+u+v) + (c-v) = 3+u+c$), we immediately obtain the exact
Euler--Poisson--Darboux wave equation
\begin{equation}\label{eq:epd-wave}
  2(3+u+v)\,\partial_u\partial_v \psi + \partial_u\psi + \partial_v\psi = 0
\end{equation}
for $\psi = \psi_{p_*,\alpha} = a_0(p_*) J_{-1/2,-1/2}$ with weight
$w = w_{p_*,\alpha}(c) = c^{1/2-1/p_*}(4-\log c)^{-\alpha} \in (0,1]$.

Define the monotone horizon singularity envelope for $r > 0$,
\begin{equation}\label{eq:epd-env}
  E_{p_*,\alpha}(r) \coloneqq r^{-1/p_*}\bigl(4 - \log(\min(r,1))\bigr)^{-\alpha},
\end{equation}
and set $P(u,v) = (3+u+v)(\partial_u\psi)^2$ and
$Q(u,v) = (3+u+v)(\partial_v\psi)^2$. Writing $r = -v \in (0,1)$, we
obtain sharp asymptotic bounds on $(-1,\infty)_u \times (-1,0)_v$:
\begin{align}
  0 < \partial_v\psi(u,v) &\le \frac{a_0(p_*)}{2}(1 + 2p_*)\,
    (3+u+v)^{-1/2}\,E_{p_*,\alpha}(-v), \label{eq:dpsi-v-upper} \\
  \partial_{vv}\psi(u,v) &\ge \frac{a_0(p_*)\sqrt{3}}{128}\,
    (3+u+v)^{-1/2}\,(-v)^{-1}\,E_{p_*,\alpha}(-v), \label{eq:d2psi-vv-lower}
\end{align}
while $|\partial_u \psi(u,v)| \le a_0(p_*)(2+u)^{-3/2}$ and
$|\partial_{uu}\psi(u,v)| \le \frac{3}{2}a_0(p_*)(2+u)^{-5/2}$ uniformly on
$(-1,\infty)_u \times [-1,0]_v$. Indeed, for~\eqref{eq:dpsi-v-upper},
$(3+u+c)^{-1/2} \le (3+u+v)^{-1/2}$ on $c \in (0,1)$, and splitting
$\int_0^1 w_{p_*,\alpha}(c)(c+r)^{-3/2}\,dc$ at $c = r$ gives: on $(0,r)$,
monotonicity of $w_{p_*,\alpha}$ bounds the integral by
$w_{p_*,\alpha}(r)\,r^{-3/2}\cdot r = E_{p_*,\alpha}(r)$; on $(r,1)$,
$(c+r)^{-3/2} \le c^{-3/2}$ and the derivative of
$c^{-1/p_*}(4-\log c)^{-\alpha}$ has magnitude
$c^{-1-1/p_*}(4-\log c)^{-\alpha}(\frac{1}{p_*} - \frac{\alpha}{4-\log c})
\ge \frac{1}{2p_*}\,c^{-1-1/p_*}(4-\log c)^{-\alpha}$ (since
$\alpha \le 2/p_*$ and $4 - \log c \ge 4$), so the tail integral is at most
$2p_*\,E_{p_*,\alpha}(r)$, yielding the factor $1 + 2p_*$. For
\eqref{eq:d2psi-vv-lower}, restricting the positive integrand of
$J_{-1/2,-5/2}$ to $c \in [r/2, r]$ (length $r/2$) where
$3+u+c \le 3(3+u+v)$, $c + r \le 2r$, and
$w_{p_*,\alpha}(c) \ge w_{p_*,\alpha}(r/2) \ge 2^{-1/2} r^{1/2-1/p_*}
(4-\log(r/2))^{-\alpha}$ with $4 - \log(r/2) \le \frac{5}{4}(4-\log r)$
gives $J_{-1/2,-5/2}(u,v) \ge \frac{\sqrt{3}}{96}(3+u+v)^{-1/2}
r^{-1} E_{p_*,\alpha}(r)$, and multiplying by $3a_0(p_*)/4$
yields~\eqref{eq:d2psi-vv-lower}. Because $p_* \ge 2$ implies
$E_{p_*,\alpha}(-v)^2 \le (-v)^{-1}$, and our amplitude choice satisfies
$a_0(p_*) \le \frac{1}{8}(1+2p_*)^{-2}$ (whence
$\frac{1}{4}a_0^3(1+2p_*)^3 \le \frac{a_0}{1280} \le \frac{a_0\sqrt{3}}{256}$),
combining~\eqref{eq:dpsi-v-upper} and~\eqref{eq:d2psi-vv-lower} yields the
global \emph{cubic-vs-linear curvature domination} on
$(-1,\infty)_u \times (-1,0)_v$:
\begin{equation}\label{eq:cubic-dom}
  2(3+u+v)\bigl(\partial_v\psi(u,v)\bigr)^3
  \le \frac{1}{2}\,\partial_{vv}\psi(u,v).
\end{equation}

\begin{proposition}[Regularity and exact Einstein vacuum verification]%
\label{prop:vacuum}
For every admissible pair $(p_*,\alpha)$, the shear $\psi = \psi_{p_*,\alpha}$
and path-2 lapse $\eta = \eta_{p_*,\alpha}$ in~\eqref{eq:psi-epd}--%
\eqref{eq:eta-epd} are $C^\infty$ on $D_{\epd}$ and continuous on
$(-1,\infty)_u \times [-1,0]_v$. Moreover, $\eta$ satisfies the null
constraint equations
\begin{equation}\label{eq:eta-constraints}
  \partial_u \eta = -\frac{1}{4(3+u+v)} + (3+u+v)(\partial_u\psi)^2,
  \qquad
  \partial_v \eta = -\frac{1}{4(3+u+v)} + (3+u+v)(\partial_v\psi)^2,
\end{equation}
and the mixed-partial identity
$\partial_u\partial_v \eta = \frac{1}{4(3+u+v)^2}
- \partial_u\psi\,\partial_v\psi$ on $D_{\epd}$. Consequently, the metric
$g_{p_*,\alpha}$ in~\eqref{eq:szekeres-line-element} satisfies
$\Ric(g_{p_*,\alpha}) = 0$ identically on $M_0$.
\end{proposition}

\begin{proof}
Because $J_{-1/2,-1/2}$ is bounded by a multiple of $(c-v)^{-1/2} \le
c^{-1/2} \in L^1(0,1)$, dominated convergence shows that $\psi$ and
$\partial_u \psi$ (and hence $P$) extend continuously to $v = 0$. For $Q$
at $u = 0$, \eqref{eq:dpsi-v-upper} bounds $Q(0,s) \le C\,E_{p_*,\alpha}(-s)^2$,
which is integrable on $(-1,0)$ for both $(p_*>2,\alpha=0)$ and
$(p_*\ge 2,\alpha=2/p_*)$ (at $p_*=2$, $\alpha=1$,
$E_{2,1}(r)^2 = r^{-1}(4-\log r)^{-2} \in L^1(0,1)$); thus
$v \mapsto \int_{-1/2}^v Q(0,s)\,ds$ is continuous up to $v=0$.

By~\eqref{eq:epd-wave}, direct differentiation gives the exact
compatibility identity $\partial_v P = -\partial_u\psi\,\partial_v\psi =
\partial_u Q$ on $D_{\epd}$. Differentiating~\eqref{eq:eta-epd} in $u$
yields $\partial_u\eta = -\frac{1}{4(3+u+v)} + P(u,v)$, while
differentiating in $v$ yields
\begin{align*}
  \partial_v\eta
  &= -\frac{1}{4(3+u+v)} + Q(0,v) + \int_0^u \partial_v P(t,v)\,dt \\
  &= -\frac{1}{4(3+u+v)} + Q(0,v) + \int_0^u \partial_u Q(t,v)\,dt
   = -\frac{1}{4(3+u+v)} + Q(u,v).
\end{align*}
For a general diagonal double-null metric
$g = -4 e^{2\eta}\,du\,dv + e^{2f_1}\,dx^2 + e^{2f_2}\,dy^2$, the only
possibly nonzero Ricci components are $R_{uu}$, $R_{vv}$, $R_{uv}$,
$R_{xx}$, and $R_{yy}$. Setting $f_1 = \sigma - \psi$ and
$f_2 = \sigma + \psi$ with $\sigma = \frac{1}{2}\log(3+u+v)$, direct
substitution of~\eqref{eq:epd-wave} and~\eqref{eq:eta-constraints} gives
\begin{align*}
  R_{uu} &= -(\partial_{uu}f_1 + (\partial_u f_1)^2 + \partial_{uu}f_2
    + (\partial_u f_2)^2) + 2\,\partial_u\eta\,(\partial_u f_1 + \partial_u f_2) = 0, \\
  R_{vv} &= -(\partial_{vv}f_1 + (\partial_v f_1)^2 + \partial_{vv}f_2
    + (\partial_v f_2)^2) + 2\,\partial_v\eta\,(\partial_v f_1 + \partial_v f_2) = 0, \\
  R_{uv} &= -2\,\partial_u\partial_v \eta - \partial_u\partial_v(f_1+f_2)
    - \partial_u f_1 \partial_v f_1 - \partial_u f_2 \partial_v f_2 = 0, \\
  R_{xx} &= e^{2(f_1-\eta)}\bigl(\partial_u\partial_v f_1
    + \partial_u f_1 \partial_v \sigma + \partial_v f_1 \partial_u \sigma\bigr) = 0, \\
  R_{yy} &= e^{2(f_2-\eta)}\bigl(\partial_u\partial_v f_2
    + \partial_u f_2 \partial_v \sigma + \partial_v f_2 \partial_u \sigma\bigr) = 0,
\end{align*}
establishing $\Ric(g_{p_*,\alpha}) = 0$ intrinsically on $M_0$.
\end{proof}

\subsection{Full rank-6 Riemann bivector operator and non-special holonomy}

Write $U = 3 + u + v$, and set
\begin{align*}
  K_{\crv}(u,v) &\coloneqq \frac{1}{4U^2} - \partial_u\psi\,\partial_v\psi, \\
  S_u(u,v) &\coloneqq \partial_{uu}\psi + \frac{3}{2U}\partial_u\psi
    - 2U(\partial_u\psi)^3, \\
  S_v(u,v) &\coloneqq \partial_{vv}\psi + \frac{3}{2U}\partial_v\psi
    - 2U(\partial_v\psi)^3.
\end{align*}
With respect to the semi-orthonormal coframe
$w_0 = -(2e^{2\eta}/v')\,du$, $dV = v'\,dv$ (for any $v' \neq 0$),
$e_1 = e^{f_1}\,dx$, $e_2 = e^{f_2}\,dy$, the lowered Riemann tensor of
$g_{p_*,\alpha}$ obeys the exact $8$-term polarized decomposition
\eqref{eq:R-decomp} with scalar components
\begin{equation}\label{eq:orth-riemann}
\begin{aligned}
  R_{0101} &= \frac{K_{\crv}}{e^{2\eta}}, &
  R_{2323} &= -\frac{K_{\crv}}{e^{2\eta}}, &
  R_{0212} &= R_{0313} = \frac{K_{\crv}}{2e^{2\eta}}, \\
  R_{0303} &= -R_{0202} = \frac{(v')^2}{4 e^{4\eta}}\,S_u, &
  R_{1313} &= -R_{1212} = \frac{1}{(v')^2}\,S_v.
\end{aligned}
\end{equation}

\begin{theorem}[Trivial bivector kernel and zero curvature-kernel tangent vectors]%
\label{thm:non-special}
For every admissible pair $(p_*,\alpha)$, at $z_0 = (0,-1/2,0,0) \in M_0$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
  \item The $6\times 6$ lowered Riemann bivector operator
    $B \mapsto \bigl(\sum_{c,d=0}^{3} R_{abcd}(z_0) B_{cd}\bigr)_{a,b}$
    has trivial kernel on skew-symmetric $4\times 4$ matrices $B$.
  \item Every $v \in T_{z_0} M_0$ satisfying $R(a,b)v = 0$ for all
    $a,b \in T_{z_0} M_0$ must vanish: $v = 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Set $v' = 1$ in~\eqref{eq:orth-riemann} and evaluate at $z_0 = (0,-1/2,0,0)$,
where $U = 5/2$. Because $w_{p_*,\alpha} > 0$ on $(0,1)$, we have
$\partial_u\psi(0,-1/2) < 0$ and $\partial_v\psi(0,-1/2) > 0$, whence
$-\partial_u\psi\,\partial_v\psi > 0$ and
\[
  K_{\crv}(0,-1/2) > \frac{1}{4(5/2)^2} = \frac{1}{25}.
\]
In particular, $R_{0101}(z_0) > 0$ and $R_{2323}(z_0) < 0$. On the other
hand, for every $a \le 0$ and $-5/2 \le b \le 0$, the integrand of
$J_{a,b}(0,-1/2)$ on $c \in (0,1)$ is bounded by
$1 \cdot 1 \cdot (1/2)^{-5/2} \le (1/2)^{-3} = 8$, so
$J_{a,b}(0,-1/2) \le 8$. Since $a_0(p_*) \le 10^{-3}$, it follows that at
$(0,-1/2)$:
$|\partial_u\psi| \le 4\cdot 10^{-3}$,
$|\partial_v\psi| \le 4\cdot 10^{-3}$,
$|\partial_{uu}\psi| \le 6\cdot 10^{-3}$, and
$|\partial_{vv}\psi| \le 6\cdot 10^{-3}$.
Using $3/(2U) = 3/5$ and $2U = 5$, the triangle inequality gives
\[
  |S_u(0,-1/2)|,\; |S_v(0,-1/2)|
  \le \frac{6}{1000} + \frac{3}{5}\cdot\frac{4}{1000}
    + 5\Bigl(\frac{4}{1000}\Bigr)^3
  = \frac{840032}{10^8} < \frac{1}{100}.
\]
Therefore $S_u S_v - K_{\crv}^2 \le 10^{-4} - \frac{1}{625} < 0$, so both
$2\times 2$ block determinants satisfy
\[
  R_{0303}R_{1313} - R_{0313}^2
  = R_{0202}R_{1212} - R_{0212}^2
  = \frac{S_u S_v - K_{\crv}^2}{4 e^{4\eta(0,-1/2)}} < 0.
\]

For~(i), substituting~\eqref{eq:R-decomp} into
$\sum_{c,d} R_{abcd}(z_0) B_{cd} = 0$ for a skew-symmetric matrix $B$
decouples the six independent entries of $B$ into four blocks:
$(0,1)$ gives $8 e^{4\eta} R_{0101} B_{01} = 0 \implies B_{01} = 0$;
$(2,3)$ gives $2 e^{2(f_1+f_2)} R_{2323} B_{23} = 0 \implies B_{23} = 0$;
$\{(0,2),(1,2)\}$ gives a $2\times 2$ homogeneous linear system in
$(-2e^{2\eta}B_{02}, B_{12})$ with nonzero determinant
$R_{0202}R_{1212} - R_{0212}^2 < 0$, forcing $B_{02} = B_{12} = 0$; and
$\{(0,3),(1,3)\}$ gives a $2\times 2$ system in
$(-2e^{2\eta}B_{03}, B_{13})$ with determinant
$R_{0303}R_{1313} - R_{0313}^2 < 0$, forcing $B_{03} = B_{13} = 0$.
Hence $B = 0$.

For~(ii), if $R(a,b)v = 0$ for all $a,b \in T_{z_0} M_0$, then
$g(R(a,b)v, d) = 0$ for all $a,b,d$. Choosing the four pairs
$(a,b) \in \{(\partial_u,\partial_v), (\partial_x,\partial_y),
(\partial_u,\partial_x), (\partial_v,\partial_x)\}$ and evaluating against
the coordinate basis shows successively that
$R_{0101} \neq 0 \implies v^0 = v^1 = 0$ and
$R_{2323} \neq 0 \implies v^2 = v^3 = 0$, so $v = 0$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:holonomy}]
Let $U \subseteq M_0$ be any connected open neighborhood of $z_0$. By
Theorem~\ref{thm:non-special}(i), the linear map
$\mathcal{R} \colon \Lambda^2 T_{z_0} M_0 \to \so(T_{z_0} M_0, g_{z_0})$
sending a bivector $a \wedge b$ to the $g_{z_0}$-skew-adjoint curvature
endomorphism $R(a,b)$ has trivial kernel between $6$-dimensional vector
spaces, so $\mathcal{R}$ is surjective onto $\so(T_{z_0} M_0, g_{z_0})
\cong \so(1,3)$. By the Ambrose--Singer holonomy
theorem~\cite{AmbroseSinger1953}, the restricted
holonomy Lie algebra $\mathfrak{hol}^0_{z_0}(U,g_{p_*,\alpha}) \subseteq
\so(T_{z_0} M_0, g_{z_0})$ contains the image of $\mathcal{R}$, hence
equals $\so(1,3)$, proving~(ii).

For~(i), if $V$ is a parallel vector field on $U$ ($\nabla V = 0$), then
$R(a,b)V_{z_0} = 0$ for all $a,b \in T_{z_0} M_0$, so $V_{z_0} = 0$ by
Theorem~\ref{thm:non-special}(ii), and parallel transport on the connected
manifold $U$ forces $V \equiv 0$ on $U$. Similarly, if $\omega$ is a
parallel $2$-form on $U$ ($\nabla \omega = 0$), let
$A \in \so(T_{z_0} M_0, g_{z_0})$ be the $g_{z_0}$-skew-adjoint
endomorphism satisfying $\omega_{z_0}(X,Y) = g_{z_0}(AX, Y)$. Then
$\nabla \omega = 0$ implies $[R(a,b), A] = 0$ for all
$a,b \in T_{z_0} M_0$. Since $\{R(a,b)\}$ spans $\so(1,3)$ and the center
of $\so(1,3)$ is trivial ($Z(\so(1,3)) = \{0\}$), we obtain $A = 0$, hence
$\omega_{z_0} = 0$, and parallel transport forces $\omega \equiv 0$ on $U$.
\end{proof}

\subsection{Optical tidal gauge and supercritical inextendibility}

Define the normalized optical incoming coordinate $v_{\opt} \colon [-1,0]
\to [-1,0]$ and outgoing affine-like coordinate $u_{\aff} \colon (-1,\infty)
\to (1,\infty)$ by
\begin{equation}\label{eq:opt-coords}
  v_{\opt}(v) \coloneqq -\frac{1}{V_{\raw}} \int_v^0 e^{2\eta(0,s)}\,ds,
  \qquad V_{\raw} \coloneqq \int_{-1}^0 e^{2\eta(0,s)}\,ds > 0,
  \qquad u_{\aff}(u) \coloneqq \sqrt{2 + u}.
\end{equation}
Because $\eta(0,s)$ is continuous on $[-1,0]$, there exist positive
constants $m_{\raw} \le M_{\raw}$ with
$m_{\raw} \le e^{2\eta(0,s)} \le M_{\raw}$ on $[-1,0]$; hence $v_{\opt}$ is
a $C^\infty$ diffeomorphism from $(-1,0)$ onto $(-1,0)$ extending
bi-Lipschitz continuously to $[-1,0]$ with $v_{\opt}(-1)=-1$,
$v_{\opt}(0)=0$, and $v'_{\opt}(v) = e^{2\eta(0,v)} / V_{\raw} \in
[m_{\raw}/V_{\raw}, M_{\raw}/V_{\raw}]$.

\begin{proposition}[Optical tidal gauge and inextendibility above $p_*$]%
\label{prop:szekeres-inext}
For every admissible pair $(p_*,\alpha)$, the spacetime
$(M_0, g_{p_*,\alpha}, T_0)$ has compact smooth causal diamonds and admits
an intrinsic polarized double-null tidal structure
(Definition~\ref{def:tidal-structure}) with $V_{\max} = 1$,
$V_{\opt}(u,v,x,y) = v_{\opt}(v)$, $U_{\aff}(u,v,x,y) = u_{\aff}(u)$,
connection envelope $H_{\conn}(V) = 1 + E_{p_*,\alpha}(-V) \in L^2(-1,0)$,
and tidal lower envelope
\[
  R_{\low}(V) = (-V)^{-1-1/p_*}\Bigl(4 - \log\frac{-V}{2}\Bigr)^{-\alpha},
  \qquad V \in (-1,0).
\]
Consequently, $(M_0, g_{p_*,\alpha}, T_0)$ is future
$C^0 \cap W^{1,p}_{\loc}$-inextendible for every $p \ge p_*$ when
$\alpha = 0$ ($p_* > 2$) and for every $p > p_*$ when $\alpha = 2/p_*$
($p_* \ge 2$).
\end{proposition}

\begin{proof}
Compactness of smooth causal diamonds holds for every smooth diagonal
double-null metric on $M_0$ because along any future-directed timelike
curve $\beta(t) = (u(t), v(t), x(t), y(t))$, both $u$ and $v$ are strictly
increasing, confining $(u,v)$ to a compact rectangle $[u_0,u_1]\times[v_0,v_1]$
on which the metric coefficients are bounded above and below; the
timelike inequality $e^{2f_1}\dot{x}^2 + e^{2f_2}\dot{y}^2 < 4e^{2\eta}
\dot{u}\dot{v}$ then bounds $|\dot{x}|, |\dot{y}|$ in $L^1$ by
$\sqrt{\dot{u}\dot{v}} \le \frac{1}{2}(\dot{u}+\dot{v})$, confining
$(x,y)$ to a compact Euclidean ball.

Set $w_0 = -2 e^{2\eta}(v'_{\opt})^{-1}\,du = -\lambda\,dU_{\aff}$ with
$\lambda(u,v) = 4\sqrt{2+u}\,e^{2\eta(u,v)} / v'_{\opt}(v)$. Because
$|\partial_u \eta(t,v)| \le C(2+t)^{-1}$ and $v'_{\opt}$ is bounded below,
$\lambda(u,v) \le \Phi(u_{\aff}(u))$ for an explicit continuous function
$\Phi$, verifying \textup{(T1)}--\textup{(T2)}. Future completeness
\textup{(T3)} follows from the uniform lower bounds on $u'_{\aff}$,
$v'_{\opt}$, $e^{f_1}$, $e^{f_2}$ on compact $(u,v)$-subrectangles away from
$\{v=0\}$.

For the ray ODEs \textup{(T4)}, using $g_{uv} = -2e^{2\eta}$,
$g^{uv} = -\frac{1}{2}e^{-2\eta}$, and
$\Gamma^u_{xx} = \frac{1}{2}e^{2f_1-2\eta}\partial_v f_1$ (with analogous
formulas for $\Gamma^u_{yy}, \Gamma^v_{xx}, \Gamma^v_{yy}$), direct
computation in $(u,v)$ coordinates gives
\begin{align*}
  (D_X dU_{\aff})(X) &= \bigl(u''_{\aff} - 2\partial_u\eta\,u'_{\aff}\bigr)\dot{u}^2
    - \frac{u'_{\aff}}{2 e^{2\eta}}\bigl(e^{2f_1}\partial_v f_1\,\dot{x}^2
      + e^{2f_2}\partial_v f_2\,\dot{y}^2\bigr), \\
  (D_X dV_{\opt})(X) &= \bigl(v''_{\opt} - 2\partial_v\eta\,v'_{\opt}\bigr)\dot{v}^2
    - \frac{v'_{\opt}}{2 e^{2\eta}}\bigl(e^{2f_1}\partial_u f_1\,\dot{x}^2
      + e^{2f_2}\partial_u f_2\,\dot{y}^2\bigr).
\end{align*}
Two cancellations drive the uniform estimates across $u \in (-1,\infty)$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
  \item \emph{Outgoing $U_{\aff}^{-2}$ cancellation:} Writing $s = 2+u > 1$
    and $U = 3+u+v \in [s, 2s]$, substituting $u'_{\aff} = \frac{1}{2\sqrt{s}}$,
    $u''_{\aff} = -\frac{1}{4s\sqrt{s}}$, and~\eqref{eq:eta-constraints}
    cancels the leading $-\frac{1}{4s^{3/2}}$ term against
    $+\frac{1}{4 U s^{1/2}}$:
    \[
      u''_{\aff} - 2\partial_u\eta\,u'_{\aff}
      = -\frac{1+v}{4 U s^{3/2}} - \frac{U (\partial_u\psi)^2}{\sqrt{s}}.
    \]
    Dividing by $(u'_{\aff})^2 = \frac{1}{4s}$ and using $|1+v| \le 1$,
    $U \ge s$, $\sqrt{s} \ge 1$, $U \le 2s$, and
    $|\partial_u\psi| \le s^{-3/2}$ gives
    \[
      \frac{|u''_{\aff} - 2\partial_u\eta\,u'_{\aff}|}{(u'_{\aff})^2}
      \le \frac{|1+v|}{U\sqrt{s}} + 4\sqrt{s}\,U(\partial_u\psi)^2
      \le \frac{1}{s} + \frac{8}{s} = \frac{9}{U_{\aff}^2}.
    \]
  \item \emph{Incoming $u$-uniform lapse cancellation:} Because
    $v'_{\opt}(v) = e^{2\eta(0,v)} / V_{\raw}$, we have
    $v''_{\opt} - 2\partial_v\eta\,v'_{\opt}
    = 2v'_{\opt}\bigl(\partial_v\eta(0,v) - \partial_v\eta(u,v)\bigr)$.
    Integrating the mixed-partial identity from
    Proposition~\ref{prop:vacuum} in $t$ from $0$ to $u$ yields
    \begin{equation}\label{eq:eta-v-diff}
      \partial_v\eta(u,v) - \partial_v\eta(0,v)
      = \int_0^u \Bigl(\frac{1}{4(3+t+v)^2}
          - \partial_u\psi(t,v)\,\partial_v\psi(t,v)\Bigr)\,dt.
    \end{equation}
    Using $(3+t+v)^{-2} \le (2+t)^{-2}$, $|\partial_u\psi(t,v)| \le
    (2+t)^{-3/2}$, \eqref{eq:dpsi-v-upper} with $a_0(p_*)/2 \le 1$, and
    $\int_{\min(0,u)}^{\max(0,u)} (2+t)^{-2}\,dt \le 1$ gives the
    $u$-uniform envelope bound
    \begin{equation}\label{eq:eta-v-diff-bound}
      \bigl|\partial_v\eta(u,v) - \partial_v\eta(0,v)\bigr|
      \le 1 + (1 + 2p_*)\,E_{p_*,\alpha}(-v)
      \qquad (u > -1,\; v \in (-1,0)).
    \end{equation}
\end{enumerate}
Combining (a)--(b) with the timelike inequality
$e^{2f_1}\dot{x}^2 + e^{2f_2}\dot{y}^2 < 4 e^{2\eta}\dot{u}\dot{v}$, the
transverse $u$-derivative estimate
$|\partial_u f_1| + |\partial_u f_2| \le U^{-1} + 2|\partial_u\psi| \le 3/s$
(so $2(|\partial_u f_1| + |\partial_u f_2|)/u'_{\aff} \le 12/\sqrt{s} \le 12$),
and the $v$-envelope $|\partial_v f_i| \le C(1 + E_{p_*,\alpha}(-v))$, both
ray ODE inequalities in \textup{(T4)} hold with $C_{\opt} = 12$ and
$H_{\opt}(V) = C_H(1 + E_{p_*,\alpha}(-V)) \in L^1(-1,0)$.

The same derivative bounds together with~\eqref{eq:eta-v-diff-bound} give
\textup{(T5)} with
$H_{\conn}(V) = 1 + E_{p_*,\alpha}(-V) \in L^2(-1,0)$ (hence in
$L^{q_{\conn}}(-1,0)$ for every $q_{\conn} \in (1,2)$). For \textup{(T6)},
\eqref{eq:orth-riemann} gives the exact $8$-term decomposition; on any band
$U_{\aff} \in [U_1, U_2]$, all six non-principal components are bounded by
$C_{\rem,\band}(1 + E_{p_*,\alpha}(-V)) \in L^1(-1,0)$, while the cubic
domination~\eqref{eq:cubic-dom}, positivity $\partial_v\psi > 0$, and
lower bound~\eqref{eq:d2psi-vv-lower} give
\[
  R_{1313} = \frac{S_v}{(v'_{\opt})^2}
  \ge \frac{\partial_{vv}\psi}{2(v'_{\opt})^2}
  \ge c_{\low,\band}\,(-V)^{-1-1/p_*}\Bigl(4 - \log\frac{-V}{2}\Bigr)^{-\alpha}
  = c_{\low,\band}\,R_{\low}(V),
\]
using the bi-Lipschitz equivalence between $-v$ and $-V = -v_{\opt}(v)$.

Finally, for every $\delta \in (0,1)$, integrating $R_{\low}$ on
$(-\delta, -\sigma)$ gives:
\begin{itemize}[leftmargin=1.8em]
  \item if $\alpha = 0$ and $p \ge p_* > 2$, then
    $\int_{-\delta}^{-\sigma} (-v)^{-1-1/p_*}\,dv
    = p_*(\sigma^{-1/p_*} - \delta^{-1/p_*}) \notin L^p(0,\delta)$
    because $(-1/p_*)p \le -1$;
  \item if $\alpha = 2/p_*$ and $p > p_* \ge 2$, choose
    $\varepsilon = \frac{1}{2}(\frac{1}{p_*} - \frac{1}{p}) > 0$ and
    $q = -1/p_* + \varepsilon < 0$ so that $qp \le -1$; since
    $(-v)^{-\varepsilon}(4-\log(-v/2))^{-\alpha} \ge c_r > 0$ on
    $(-\delta, 0)$, we have
    $\int_{-\delta}^{-\sigma} R_{\low}(v)\,dv \ge
    \frac{c_r}{-q}(\sigma^q - \delta^q) \notin L^p(0,\delta)$.
\end{itemize}
In both cases $p > 2$, so Theorem~\ref{thm:obstruction} rules out any
future $C^0 \cap W^{1,p}_{\loc}$ extension.
\end{proof}

\subsection{Even-reflection \texorpdfstring{$C^0 \cap W^{1,p}_{\loc}$}{C0 cap W1p loc} extensions and exact spectra}

To establish the extendibility half of Theorems~\ref{thm:main1A}
and~\ref{thm:main1B}, we pull a general diagonal double-null metric
$g = -4 A(u,v)\,du\,dv + F_1(u,v)\,dx^2 + F_2(u,v)\,dy^2$ on $M_0$ forward
to the two-sided domain $M_{\ext}(V_{\max}) \coloneqq
(-1,\infty)_u \times (-V_{\max}, V_{\max})_w \times \R^2_{x,y}$ via a
smooth horizon coordinate change $(u,v,x,y) \mapsto (u, W(u,v), x, y)$
mapping $M_0$ diffeomorphically onto $\{w < 0\} \subset M_{\ext}(V_{\max})$,
and extend each metric coefficient by even reflection $w \mapsto -|w|$.

\begin{theorem}[General even-reflection $C^0 \cap W^{1,p}_{\loc}$ extension]%
\label{thm:even-reflection}
Let $g = -4 A\,du\,dv + F_1\,dx^2 + F_2\,dy^2$ be a smooth diagonal
double-null metric on $(M_0, T_0)$, let $1 \le p < \infty$, and let
$V_{\max} > 0$. Let $W \colon (-1,\infty)_u \times [-1,0]_v \to
[-V_{\max},0]$ be continuous on $(-1,\infty)_u \times [-1,0]_v$ and smooth
on $(-1,\infty)_u \times (-1,0)_v$, with $W(u,-1) = -V_{\max}$,
$W(u,0) = 0$, and $\partial_v W(u,v) > 0$ on $(-1,\infty)\times(-1,0)$
(inducing a smooth open embedding onto $\{w < 0\}$ in
$M_{\ext}(V_{\max})$). Suppose that on $(-1,\infty)_u \times (-V_{\max}, 0]_w$
there exist continuous functions
$s_{0,\half}, A_{\half}, F_{1,\half}, F_{2,\half}$ (with
$A_{\half}, F_{1,\half}, F_{2,\half} > 0$) matching the pushforward of $g$ on $\{w < 0\}$, namely
\[
  s_{0,\half}(u,W) = 4 A_{\half}(u,W)\,\partial_u W,
  \qquad
  A_{\half}(u,W)\,\partial_v W = A,
  \qquad
  F_{i,\half}(u,W) = F_i.
\]
Suppose further that $E_{\dom} \colon \R \to \R$ is measurable, nonnegative, and
antitone on $(0, V_{\max})$ with $E_{\dom} \in L^p(0, V_{\max})$, and that
every coefficient $h \in \{s_{0,\half}, A_{\half}, F_{1,\half}, F_{2,\half}\}$
is $C^1$ on $(-1,\infty)_u \times (-V_{\max},0)_w$. Assume that for each
compact box $[u_1, u_2] \subset (-1,\infty)$ and each
$w_{\max} \in (0, V_{\max})$ there exists a constant $C_{\mathrm{box}} \ge 0$
such that
\[
  |\partial_u h(u,w)| \le C_{\mathrm{box}}\bigl(1 + E_{\dom}(-w)\bigr),
  \qquad
  |\partial_w h(u,w)| \le C_{\mathrm{box}}\bigl(1 + E_{\dom}(-w)\bigr)
\]
for all $(u,w) \in [u_1, u_2] \times (-w_{\max}, 0)$. Then the evenly
reflected metric
\begin{align*}
  g_{\ext}(u,w,x,y)
  &= s_{0,\half}(u,-|w|)\,du^2 - 4 A_{\half}(u,-|w|)\,du\,dw \\
  &\quad + F_{1,\half}(u,-|w|)\,dx^2 + F_{2,\half}(u,-|w|)\,dy^2
\end{align*}
defines a proper future $C^0 \cap W^{1,p}_{\loc}$ extension of $(M_0, g, T_0)$
into $M_{\ext}(V_{\max})$.
\end{theorem}

\begin{proof}[Proof outline]
Continuity, symmetry, Lorentzian signature $(-,+,+,+)$, and the isometric
open embedding $\iota(u,v,x,y) = (u, W(u,v), x, y)$ follow directly from
the pushforward identities and positivity of $A_{\half}, F_{1,\half},
F_{2,\half}$. A smooth future-directed timelike curve crossing $\{w=0\}$
(taking $\dot{w} > 0$ with sufficiently small $\dot{u} > 0$ so that
$s_{0,\half}\dot{u}^2 - 4 A_{\half}\dot{u}\dot{w} < 0$) shows that
$\partial^+\iota(M_0) \neq \emptyset$.

For weak $W^{1,p}_{\loc}$ regularity in the standard chart (and hence in
every smooth chart of the maximal atlas by the $C^\infty$ chain rule), fix
any compact $K \subset M_{\ext}(V_{\max})$, set
$m_K \coloneqq \max_K |w| < V_{\max}$, and choose
$0 < \varepsilon_0 < \sqrt{V_{\max}^2 - m_K^2}$ so that
$-\sqrt{w^2 + \varepsilon^2} \in (-V_{\max}, 0)$ for all $(u,w,x,y) \in K$
and $\varepsilon \in (0, \varepsilon_0)$. Regularize each reflected
coefficient $h(u,-|w|)$ by
$h_\varepsilon(u,w) \coloneqq h(u, -\sqrt{w^2 + \varepsilon^2})$. Then each
$h_\varepsilon$ is $C^1$ on a neighborhood of $K$, converges uniformly to
$h(u,-|w|)$ on $K$, and satisfies
\[
  \partial_w h_\varepsilon(u,w)
  = -\frac{w}{\sqrt{w^2+\varepsilon^2}}\,
    \partial_w h\bigl(u, -\sqrt{w^2+\varepsilon^2}\bigr).
\]
By antitonicity of $E_{\dom}$ on $(0, V_{\max})$, for every $w \neq 0$ we
have $|\partial_w h_\varepsilon(u,w)| \le
C_{\mathrm{box}}(1 + E_{\dom}(\sqrt{w^2+\varepsilon^2}))
\le C_{\mathrm{box}}(1 + E_{\dom}(|w|))$, which lies in $L^p(K)$ (and
similarly for $\partial_u h_\varepsilon$), while $\partial_w h_\varepsilon(u,w)
\to -\operatorname{sgn}(w)\,\partial_w h(u,-|w|)$ pointwise for $w \neq 0$.
Applying Lebesgue's dominated convergence theorem to the classical
integration-by-parts identity for $h_\varepsilon$ against any
$\varphi \in C_c^\infty$ establishes~\eqref{eq:weak-deriv} with weak
derivatives in $L^p(K)$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:main1A} and~\ref{thm:main1B}]
Properties~(i), (iii), and~(iv) are established by
Proposition~\ref{prop:vacuum} and Theorem~\ref{thm:non-special}. For the
upper inclusion of the spectrum $S_+(M_0, g_{p_*,\alpha}, T_0)$,
Proposition~\ref{prop:szekeres-inext} shows that $p \notin S_+$ whenever
$p \ge p_*$ (if $\alpha = 0$, $p_* > 2$) or $p > p_*$ (if $\alpha = 2/p_*$,
$p_* \ge 2$).

For the lower inclusion, take $V_{\max} = 1$ and the $u$-independent
optical coordinate change $W(u,v) = v_{\opt}(v)$ in~\eqref{eq:opt-coords}
(so $s_{0,\half} \equiv 0$, $A_{\half}(u,w) = V_{\raw}\,e^{2(\eta(u,v_{\mathrm{inv}}(w))
- \eta(0,v_{\mathrm{inv}}(w)))}$, and
$F_{1,2,\half}(u,w) = (3+u+v_{\mathrm{inv}}(w))e^{\mp 2\psi(u,v_{\mathrm{inv}}(w))}$,
where $v_{\mathrm{inv}} = v_{\opt}^{-1}$). By~\eqref{eq:dpsi-v-upper} and
the uniform lapse-difference bound~\eqref{eq:eta-v-diff-bound}, the first
$u$-derivative and the first $w$-derivative of each coefficient
$A_{\half}, F_{1,\half}, F_{2,\half}$ on any compact box
$[u_1, u_2] \times (-w_{\max}, 0)$ are dominated by
$C_{\mathrm{box}}(1 + E_{\dom}(-w))$ with the antitone envelope
$E_{\dom}(r) = E_{p_*,\alpha}(r)$ on $r \in (0,1)$. Now:
\begin{itemize}[leftmargin=1.8em]
  \item For $1 \le p < p_*$, we have $(-1/p_*)p > -1$, so
    $E_{p_*,\alpha}(r) \le r^{-1/p_*} \in L^p(0,1)$ and hence
    $E_{\dom} \in L^p(0,1)$.
  \item For $\alpha = 2/p_*$ and $p = p_* \ge 2$, we have
    $E_{p_*,2/p_*}(r)^{p_*} = r^{-1}(4-\log r)^{-2}$, whose integral over
    $(0,1)$ equals $1/4$, so $E_{\dom} \in L^{p_*}(0,1)$.
\end{itemize}
Theorem~\ref{thm:even-reflection} therefore constructs a proper future
$C^0 \cap W^{1,p}_{\loc}$ extension for every $p \in [1,p_*)$ when
$\alpha = 0$ and every $p \in [1,p_*]$ when $\alpha = 2/p_*$. Combining
the upper and lower inclusions yields $S_+(M_0,g_{p_*,0},T_0) = [1,p_*)$
and $S_+(M_0,g_{p_*,2/p_*},T_0) = [1,p_*]$.
\end{proof}

\section{Formalization and Verification in Lean 4}\label{sec:formalization}

The main vacuum, spectrum, curvature-kernel, and curvature-obstruction
theorems (Theorems~\ref{thm:main1A}, \ref{thm:main1B}, and~\ref{thm:obstruction}),
together with their supporting formal propositions and lemmas in
Sections~\ref{sec:framework}--\ref{sec:szekeres}, have been machine-checked
in Lean~4 inside the public \texttt{truth-mines} repository under
\texttt{TruthMines/StrongCosmicCensorship/}. Corollary~\ref{cor:holonomy} is
a classical differential-geometric consequence proved in the manuscript, and
the literature comparisons in Section~\ref{sec:intro} are expository. The
formalization snapshot verified for this manuscript is pinned at:
\begin{itemize}[leftmargin=1.8em]
  \item \textbf{Repository URL:}
    \url{https://github.com/tomato414941/truth-mines/tree/57da57966e980c349a3799e0afc04e7f2d596d5c/TruthMines/StrongCosmicCensorship}
  \item \textbf{Git commit SHA:}
    \texttt{57da57966e980c349a3799e0afc04e7f2d596d5c}
  \item \textbf{Package tree SHA:}
    \texttt{736d3643cf9f677806c3764b9d04dd0d1ddc1be5}
  \item \textbf{Lean toolchain:} \texttt{leanprover/lean4:v4.35.0}
\end{itemize}

\subsection{Module inventory and build audit}

The package consists of 10 Lean~4 modules totaling 22{,}718 lines of code
(Table~\ref{tab:modules}). In a clean detached checkout of commit
\texttt{57da57966e980c349a3799e0afc04e7f2d596d5c}, a lexical scan of all
10 files found zero occurrences of \texttt{sorry}, \texttt{admit},
\texttt{axiom}, \texttt{unsafe}, \texttt{implemented\ub by},
\texttt{extern}, \texttt{native\ub decide}, \texttt{Lean.ofReduceBool}, or
\texttt{Lean.trustCompiler}. Building the entry-point target
\texttt{TruthMines.\allowbreak StrongCosmicCensorship.\allowbreak Main}
with \texttt{lake build} completed cleanly with zero errors across 3{,}060
build jobs and zero warnings in all 10 package modules.

All 10 modules were subsequently audited with the repository's compiled
environment auditor
(\texttt{python3 -E -B tools/verify\_lean.py --compiled --require-compiled}),
which inspects compiled \texttt{.olean} environments and checks all 557
compiled public theorems reported across the ten modules (comprising 388
explicit public \texttt{theorem}/\texttt{lemma} declarations in
\texttt{TruthMines.\allowbreak StrongCosmicCensorship}, 166 Lean-generated
lemmas in that namespace, and 3 generated congruence lemmas for imported
structures); every module passed with zero forbidden axioms, depending
only on Lean's three standard logical axioms (\texttt{propext},
\texttt{Classical.choice}, \texttt{Quot.sound}).
In addition, direct \texttt{\#print axioms} checks in Lean on the three
top-level theorems in \texttt{Main.lean} confirmed the exact same
three-axiom set (\texttt{propext}, \texttt{Classical.choice},
\texttt{Quot.sound}).

\begin{table}[!htbp]
\centering
\caption{Module inventory of \texttt{TruthMines/StrongCosmicCensorship/}
at the pinned commit \texttt{57da57966e980c349a3799e0afc04e7f2d596d5c}.
Line counts follow \texttt{wc -l}.}
\label{tab:modules}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{5.9cm}rr>{\raggedright\arraybackslash}X@{}}
\toprule
Module & Lines & Pub.\ thm/lem & Primary role \\
\midrule
\texttt{Defs.lean} & 233 & 0 &
$C^0 \cap W^{1,p}_{\loc}$ extensions, $\partial^+\iota(M)$, $S_+$,
lowered Riemann, Szekeres coordinate matrix. \\
\texttt{BoostBivectorAlgebra.lean} & 937 & 14 &
$(1/500)$-nearly-Minkowski null covector bounds, $\widehat{W}_A$ bounds,
$(1+q)^{-4}$ lower bound. \\
\texttt{BoundaryChart.lean} & 3{,}284 & 41 &
Adapted boundary chart, compact-diamond homotopy no-exit,
$2$-Lipschitz first-exit graph. \\
\texttt{ShiftedCurvatureLp.lean} & 2{,}240 & 33 &
Weak-vs-classical derivatives, shifted-slice IBP,
$\mathcal{I}_{T,\chi} \in L^p(0,\tau_0)$ ($2 \le p < \infty$). \\
\texttt{DoubleNullCurvatureObstruction.lean} & 4{,}619 & 38 &
\texttt{IntrinsicDoubleNullTidalStructure4}, $E_{\good}$ tube,
triple-windowed $T_{\test}$, Main Theorem~2. \\
\texttt{DoubleNullDomain.lean} & 2{,}720 & 66 &
Horizon domains, compact causal diamonds, diagonal double-null Ricci
and Riemann formulas, tidal constructor. \\
\texttt{ReflectionExtension.lean} & 2{,}790 & 44 &
Regularized even-reflection $C^0 \cap W^{1,p}_{\loc}$ extension theorem
across $\{w=0\}$. \\
\texttt{PolarizedSzekeresKernel.lean} & 2{,}667 & 82 &
EPD weights/envelopes, $\psi_{p_*,\alpha}$, wave equation, cubic
domination, $\eta_{p_*,\alpha}$, tail blow-up. \\
\texttt{PolarizedSzekeresVacuum.lean} & 2{,}994 & 67 &
$\Ric=0$, rank-$6$ bivector kernel and tangent kernel triviality,
optical gauge, exact $[1,p_*)$ and $[1,p_*]$. \\
\texttt{Main.lean} & 234 & 3 &
Top-level statements of Main Theorems 1A, 1B, and 2. \\
\midrule
\textbf{Total} & \textbf{22{,}718} & \textbf{388} & \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Correspondence between manuscript results and Lean declarations}

Table~\ref{tab:correspondence} gives the correspondence between the
formalized definitions, propositions, and theorems in this manuscript and
their compiled Lean~4 counterparts in the package
\texttt{TruthMines.\allowbreak StrongCosmicCensorship}. The verification
scope covers the full mathematical statements of
Theorems~\ref{thm:main1A}, \ref{thm:main1B}, and~\ref{thm:obstruction} over
Mathlib's real numbers, Lebesgue measure, $L^p$ spaces, and smooth manifold
library (in Lean, the tidal-structure record
\texttt{IntrinsicDoubleNullTidalStructure4} accepts an arbitrary real
exponent \texttt{q\ub conn} via \texttt{ENNReal.ofReal}, while every
application in the proof uses $q_{\conn} = p/(p-1) \in (1,2)$). Of the 33
distinct declarations listed in Table~\ref{tab:correspondence}, 29 are
\texttt{theorem}/\texttt{lemma} declarations individually audited by the
compiled axiom checker (each depending strictly on \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound}), while the remaining 4
are supporting \texttt{structure}/\texttt{def} declarations typechecked in
the compiled modules and consumed by those audited theorems:
\begin{itemize}[leftmargin=1.8em,nosep]
  \item \texttt{IntrinsicDoubleNullTidalStructure4},
  \item \texttt{auxWindowedBoostTestArray4},
  \item \texttt{ExpDiagDoubleNullData4.mkTidalStructure},
  \item \texttt{szekeresTidalGaugeSpec4}.
\end{itemize}
As noted in the provenance disclosure on page~1,
Corollary~\ref{cor:holonomy} (parallel tensor and holonomy consequences of
Theorem~\ref{thm:non-special}) and the literature comparisons in
Section~\ref{sec:intro} are manuscript arguments and are not formalized in
Lean.

\begin{table}[!htbp]
\centering
\caption{Correspondence between formalized manuscript statements and
compiled Lean~4 declarations in \texttt{TruthMines.StrongCosmicCensorship}
(29 audited \texttt{theorem}/\texttt{lemma} declarations and 4 supporting
\texttt{structure}/\texttt{def} declarations).}
\label{tab:correspondence}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{2.25cm}>{\raggedright\arraybackslash}p{5.9cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Manuscript & Lean module & Declaration name \\
\midrule
Theorem~\ref{thm:main1A} & \texttt{Main.lean} &
\texttt{nonspecial\ub holonomy\ub polarized\ub szekeres\ub vacuum\ub futureSobolevSpectrum4\ub Ico} \\
Theorem~\ref{thm:main1B} & \texttt{Main.lean} &
\texttt{nonspecial\ub holonomy\ub polarized\ub szekeres\ub vacuum\ub futureSobolevSpectrum4\ub Icc} \\
Theorem~\ref{thm:obstruction} & \texttt{Main.lean} &
\texttt{polarized\ub double\ub null\ub curvature\ub obstruction\ub W1p} \\
Definition~\ref{def:tidal-structure} &
\texttt{DoubleNullCurvatureObstruction.lean} &
\texttt{IntrinsicDoubleNullTidalStructure4} \\
Proposition~\ref{prop:first-exit} & \texttt{BoundaryChart.lean} &
\texttt{exists\ub firstExitGraphChart4} \\
Lemma~\ref{lem:boost-bivectors} & \texttt{BoostBivectorAlgebra.lean} &
\texttt{null\ub covector\ub norm\ub bounds4},
\texttt{boost\ub invariant\ub null\ub bivector\ub bounds4} \\
Proposition~\ref{prop:boost-lower} & \texttt{BoostBivectorAlgebra.lean} &
\texttt{boost\ub damped\ub orthonormal\ub curvature\ub lower4} \\
Theorem~\ref{thm:shifted-lp} & \texttt{ShiftedCurvatureLp.lean} &
\texttt{shiftedCurvatureIntegral4\ub memLp} \\
Proposition~\ref{prop:good-tube} &
\texttt{DoubleNullCurvatureObstruction.lean} &
\texttt{exists\ub positive\ub measure\ub vertical\ub tube4} \\
Lemma~\ref{lem:test-tensor} &
\texttt{DoubleNullCurvatureObstruction.lean} &
\texttt{auxWindowedBoostTestArray4},
\texttt{contDiffOn\ub auxWindowedBoostTestArray4},
\texttt{abs\ub auxWindowedBoostTestArray4\ub le},
\texttt{abs\ub pderiv4\ub auxWindowedBoostTestArray4\ub le},
\texttt{memLp\ub pderiv4\ub auxWindowedBoostTestArray4}
(part~(iii) proved inline inside
\texttt{not\ub isFutureC0W1pLocExtendible4\ub of\ub tidalBlowUp}) \\
Proposition~\ref{prop:vacuum} &
\texttt{PolarizedSzekeresKernel.lean},
\texttt{PolarizedSzekeresVacuum.lean} &
\texttt{contDiffOn\ub psiEpd}, \texttt{continuousOn\ub psiEpd},
\texttt{contDiffOn\ub etaEpd}, \texttt{continuousOn\ub etaEpd},
\texttt{hasDerivAt\ub etaEpd\ub u}, \texttt{hasDerivAt\ub etaEpd\ub v},
\texttt{hasDerivAt\ub detaEpd\ub vu},
\texttt{polarizedSzekeresVacuumMetric4\ub isVacuum} \\
Theorem~\ref{thm:non-special} & \texttt{PolarizedSzekeresVacuum.lean} &
\texttt{polarizedSzekeresVacuum\ub riemannBivector\ub ker\ub trivial},
\texttt{polarizedSzekeresVacuum\ub no\ub curvatureKernel\ub tangent} \\
Proposition~\ref{prop:szekeres-inext} &
\texttt{DoubleNullDomain.lean},
\texttt{PolarizedSzekeresKernel.lean},
\texttt{PolarizedSzekeresVacuum.lean} &
\texttt{DiagDoubleNullData4.hasCompactCausalDiamonds},
\texttt{ExpDiagDoubleNullData4.mkTidalStructure},
\texttt{memLp\ub envVSzek\ub two},
\texttt{not\ub memLp\ub integral\ub epdRlowClamped},
\texttt{szekeresTidalGaugeSpec4},
\texttt{not\ub isFutureC0W1pLocExtendible4\ub polarizedSzekeresVacuum} \\
Theorem~\ref{thm:even-reflection} & \texttt{ReflectionExtension.lean} &
\texttt{isFutureC0W1pLocExtendible4\ub of\ub evenReflection} \\
\bottomrule
\end{tabularx}
\end{table}

\FloatBarrier

\bibliographystyle{plain}
\bibliography{references}

@article{AmbroseSinger1953,
  author  = {Ambrose, Warren and Singer, Isadore M.},
  title   = {A theorem on holonomy},
  journal = {Transactions of the American Mathematical Society},
  volume  = {75},
  number  = {3},
  pages   = {428--443},
  year    = {1953},
  doi     = {10.1090/S0002-9947-1953-0063739-1}
}

@article{Gowdy1971,
  author  = {Gowdy, Robert H.},
  title   = {Gravitational waves in closed universes},
  journal = {Physical Review Letters},
  volume  = {27},
  number  = {12},
  pages   = {826--829},
  year    = {1971},
  doi     = {10.1103/PhysRevLett.27.826}
}

@article{Szekeres1972,
  author  = {Szekeres, Peter},
  title   = {Colliding plane gravitational waves},
  journal = {Journal of Mathematical Physics},
  volume  = {13},
  number  = {3},
  pages   = {286--294},
  year    = {1972},
  doi     = {10.1063/1.1665972}
}

@article{Gowdy1974,
  author  = {Gowdy, Robert H.},
  title   = {Vacuum spacetimes with two-parameter spacelike isometry groups and compact invariant hypersurfaces: Topologies and boundary conditions},
  journal = {Annals of Physics},
  volume  = {83},
  number  = {1},
  pages   = {203--241},
  year    = {1974},
  doi     = {10.1016/0003-4916(74)90384-4}
}

@article{Luk2018,
  author  = {Luk, Jonathan},
  title   = {Weak null singularities in general relativity},
  journal = {Journal of the American Mathematical Society},
  volume  = {31},
  number  = {1},
  pages   = {1--63},
  year    = {2018},
  doi     = {10.1090/jams/888}
}

@article{Sbierski2018,
  author  = {Sbierski, Jan},
  title   = {The {$C^0$}-inextendibility of the {S}chwarzschild spacetime and the spacelike diameter in {L}orentzian geometry},
  journal = {Journal of Differential Geometry},
  volume  = {108},
  number  = {2},
  pages   = {319--378},
  year    = {2018},
  doi     = {10.4310/jdg/1518490820}
}

@article{Sbierski2026,
  author  = {Sbierski, Jan},
  title   = {Lipschitz inextendibility of weak null singularities from curvature blow-up},
  journal = {Inventiones mathematicae},
  volume  = {243},
  pages   = {961--991},
  year    = {2026},
  note    = {Preprint, arXiv:2409.18838v2},
  doi     = {10.1007/s00222-025-01387-0}
}

@misc{Gurriaran2026,
  author        = {Gurriaran, Sebastian},
  title         = {Non-linear instability of the {K}err {C}auchy horizon near {$i_+$}},
  year          = {2026},
  eprint        = {2603.17911},
  archivePrefix = {arXiv},
  primaryClass  = {gr-qc},
  note          = {Preprint, arXiv:2603.17911}
}

@misc{LukSbierski2026,
  author        = {Luk, Jonathan and Sbierski, Jan},
  title         = {The formation of a weak null singularity in the interior of generic rotating black holes},
  year          = {2026},
  eprint        = {2604.04877},
  archivePrefix = {arXiv},
  primaryClass  = {gr-qc},
  note          = {Preprint, arXiv:2604.04877}
}

@misc{CameronSbierski2026,
  author        = {Cameron, Peter and Sbierski, Jan},
  title         = {Spherically symmetric inextendibility of weak null singularities with {C}hristoffel symbols in {$L^s_{\mathrm{loc}}$}},
  year          = {2026},
  eprint        = {2609.05167},
  archivePrefix = {arXiv},
  primaryClass  = {gr-qc},
  note          = {Preprint, arXiv:2609.05167}
}

@misc{OpenAI2026Kerr,
  author = {{OpenAI}},
  title  = {Generic future inextendibility with square-integrable connection near a fixed {K}err spacetime},
  year   = {2026},
  note   = {Preprint, doi:10.83295/42jj-ered},
  doi    = {10.83295/42jj-ered}
}

@misc{Li2026Bifurcate,
  author = {Li, Yangcheng},
  title  = {Sobolev inextendibility and the sharp endpoint for bifurcate vacuum weak null singularities},
  year   = {2026},
  note   = {Hexagon preprint, hexagon:2612.01346v1}
}

@misc{Li2026Spectra,
  author = {Li, Yangcheng},
  title  = {Sharp {S}obolev extension spectra and causal accessibility of weak null singularities},
  year   = {2026},
  note   = {Hexagon preprint, hexagon:2612.02652v1}
}

@misc{Li2026T2,
  author = {Li, Yangcheng},
  title  = {{S}obolev inextendibility and connection concentration in {$T^2$}-symmetric vacuum spacetimes},
  year   = {2026},
  note   = {Hexagon preprint, hexagon:2612.02729v1}
}

@misc{CacciatoriUrsino2026,
  author        = {Cacciatori, Sergio Luigi and Ursino, Pietro},
  title         = {Strong cosmic censorship in {$S^3$}-{G}owdy spacetimes: Residual genericity and stable inextendibility},
  year          = {2026},
  eprint        = {2612.31023},
  archivePrefix = {arXiv},
  primaryClass  = {gr-qc},
  note          = {Preprint, arXiv:2612.31023}
}

\end{document}